\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Polynomial least singular value bounds for random regular digraphs and spectral limits of weighted lifts}}
\title[Fixed-degree digraphs and weighted lifts]{Polynomial least singular value bounds for random regular digraphs and spectral limits of weighted lifts}
\author{Eren Ercan}
\email{eren321@gmail.com}
\subjclass[2020]{Primary 60B20, 15B52; Secondary 05C80, 46L54, 15A18}
\keywords{regular digraph, least singular value, permutation matrix, Brown measure, random lift}
\begin{document}
\begin{abstract}
Let $A$ be uniform among zero-one matrices with fixed row and column sums $d\ge3$. On the complement of the constants the least singular value of $A-zI$ exceeds $N^{-a(d)}$ with probability tending to one, uniformly in the deterministic complex shift. The bound holds in the configuration model, and for $d=2$ away from the origin. We give a full-space version for bounded sparse perturbations under a quantitative condition on their row and column sums.

For permutation pencils we also treat repeated letters and Laurent coefficients. For weighted random lifts we prove a fixed-parameter determinant theorem under a matching condition, derive spectral limits with feedback and construct a cofinal sequence of Schreier covers.
\end{abstract}
\maketitle
The polynomial bound is Theorem~\ref{p42:regular}. Its sparse version, Theorem~\ref{p42:sparse}, applies before the constant direction is removed. The order of quantifiers matters. A shift chosen after observing the matrix could be an eigenvalue.

The deterministic eigenvalue $d$ and a singularity produced by a preserved form give different events. In Theorem~\ref{p42:regular} the first is removed by restriction to the orthogonal complement of the constants. In Theorem~\ref{p43:fixed} the second has limiting probability $1/2$ on a branching component. A polynomial lower bound for the second singular value still holds in that case.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:43]{Fixed shifts of a rational permutation matrix} & \pageref{part:43}\\
II. & \hyperref[part:42]{Uniform shifts of random regular digraphs} & \pageref{part:42}\\
III. & \hyperref[part:46]{Laurent coefficients and repeated paths} & \pageref{part:46}\\
IV. & \hyperref[part:unitIV]{Weighted lifts, fixed determinants and Schreier covers} & \pageref{part:unitIV}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{Fixed shifts of a rational permutation matrix}{43}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p43:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p43:#1}, \hyperref[p43:proof:#1]{proof on p.~\pageref*{p43:proof:#1}}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\U}{\mathbb T}
\newcommand{\D}{\Delta}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\diam}{\operatorname{diam}}
\section{The obstruction at a fixed parameter}\label{p43:sec1}
Write $Sx(v)=x(\sigma(v))$ on $N$ sites and similarly $P_i x(v)=x(\sigma_i(v))$, $1\le i\le d$, for independent uniform permutations. Set $\Pi=\diag(P_i)$. A rational matrix $K(w)$ of order $d$ acts by entrywise evaluation at $S$. Write
\[
      B=\Pi-K(S),\qquad K^\sharp(w)=K(w^{-1})^t .
\]
The transpose is bilinear, even for complex coefficients. Use increasing singular values $s_1,s_2,\ldots$.

Draw an edge $i\to j$ for each nonzero rational entry $K_{ij}$. Assume the graph is strongly connected, with at least one edge. Call it branching if some row has two edges or a nonzero entry is not a scalar multiple of a Laurent monomial. Until the final section assume branching, no poles of $K$ on $\U$ and $\det(I-K(1))\ne0$. A kernel of $I-K(1)$ would already give a constant null vector.

\begin{maintheorem}\label{p43:fixed}
There exists $a<\infty$ such that $s_2(B)>N^{-a}$ with probability tending to one. Consider the equation
\begin{equation}\label{p43:ob}
           K^\sharp D K=D,\qquad
           D\text{ constant, diagonal and nonsingular}.
\end{equation}
If it has no solution, $s_1(B)>N^{-a}$ with probability tending to one, after increasing $a$ if necessary. If it has a solution, put $O=\Pi^{-1}K(S)$. With probability tending to one the following alternatives hold:
\begin{align*}
  \det O\ne(-1)^{dN}&\quad\Longrightarrow\quad \dim\ker B=1,\\
  \det O=(-1)^{dN}&\quad\Longrightarrow\quad s_1(B)>N^{-a}.
\end{align*}
Each determinant sign has probability one half for $N\ge2$.
\end{maintheorem}

For example $K(w)=-(w-r)/(1-rw)$ with $0<r<1$ satisfies \eqref{p43:ob}. At this fixed parameter singularity occurs with limiting probability one half. Multiplication of $K$ by a scalar of modulus different from one removes the obstruction, provided the scalar is nonzero and the constant mode is invertible. For constant matrices with branching, an elementary sufficient condition for the second assertion of Theorem~\ref{p43:fixed} is $\det K\notin\{0,1,-1\}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick,font=\small]
\node[draw=MidnightBlue,fill=MidnightBlue!5,minimum width=31mm,minimum height=11mm] (a) at (0,1.7) {$X,\ \Pi^tY$};
\node[draw=MidnightBlue,fill=MidnightBlue!5,minimum width=31mm,minimum height=11mm] (b) at (7.9,1.7) {$\Pi X,\ Y$};
\draw[->,MidnightBlue] (a) -- node[above] {same permutation} node[below] {on both labels} (b);
\node[draw=teal,fill=teal!5,minimum width=31mm,minimum height=9mm] (c) at (0,-.5) {$X_j+c_j(\Pi^tY)_j$};
\node[draw=teal,fill=teal!5,minimum width=31mm,minimum height=9mm] (d) at (7.9,-.5) {$(\Pi X)_i+c_iY_i$};
\draw[->] (a)--node[left] {atom} (c);
\draw[->] (b)--node[right] {atom} (d);
\draw[->,BrickRed] (d)--node[above] {$c_i(K^\sharp)^{-1}_{ij}=K_{ij}c_j$} node[below] {as rational functions} (c);
\end{tikzpicture}
\caption{A switch tests the sum of two responses. The paired labels agree after permutation. Lemma~\ref{p43:deficient} first forces full rank. An atom at the right forces an atom at the left by elimination along a cycle of $S$. Two different incoming labels force the atomic direction to be unique. The bottom identity for all entries then gives \eqref{p43:ob} with $D=\diag(c_i^{-1})$.}\label{p43:pairpic}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Fixed parameters&Theorem~\go{fixed}. The joint test is Proposition~\go{pairtest}.\\
Sparse right sides&Lemma~\go{spread} and Proposition~\go{single} allow exceptional sites.\\
Paired directions&Lemmas~\go{entropy}, \go{slope} and \go{deficient} pass from atoms to a diagonal bilinear form.\\
Determinants&Theorem~\go{log} includes the product with the kernel omitted.\\
Unbounded inverses&Theorem~\go{feedback} gives the rational eigenvalue law. Theorem~\go{poles} allows poles on the circle.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip

He and Huang \cite[Section 7]{b43-hh} use switchings in the study of directed regular graphs. Bordenave and Collins \cite{b43-bc} establish strong convergence for permutations off constants. The logarithm at zero requires a least singular value estimate. In Part~III we integrate a switching comparison over the spectral parameter for triangular rational realizations with Laurent coefficients. Here a pair of forced equations replaces that integration and gives a test at a single parameter. We include the growth and entropy arguments with the changes needed for forcing.

\section{Forcing at a bounded number of sites}\label{p43:sec2}
We allow $BX=F$ where $F$ is arbitrary at a bounded number of prescribed sites and small elsewhere. The sites can be sampled independently of the permutations. For $u>0$ let $E_u=\{(i,v):|X_i(v)|\ge u\}$.
\begin{lemma}\label{p43:spread}
There are $A>1$ and $c,\delta,\eta>0$ such that with probability tending to one, for all such equations and all $u>0$ with $\lvert F_i(v)\rvert\le cu$ off the prescribed sites,
\[
                 |E_{u/A}|\ge(1+\eta)|E_u|
                 \qquad(1\le |E_u|\le\delta N).
\]
\end{lemma}
\begin{proof}\pf{spread}
Write $QK=L$ with $Q$ a scalar Laurent polynomial having no circle zeros and $L$ Laurent polynomial. Set $Y=\Pi X$, so $Q(S)Y-L(S)X=Q(S)F$. Each matched value of $X$ and $Y$ gives two ends of an arrow. Mark the $k=|E_u|$ arrows. If the exponents of $Q,L$ have modulus at most $M$, group marked ends into components by joining ends within $2M+2$ steps on a cycle of $\sigma$. Omit components touching a cycle of length at most $10M+10$ or within $2M+2$ steps of a prescribed site.

For every fixed $\epsilon>0$, with high probability at least $(1-\epsilon)k$ components remain for every selection of $k\le\delta N$ arrows if $\delta$ is sufficiently small. Conditional on $\sigma$, suppose at most $J$ sites occur on short cycles. For $v$ retained components choose their first ends in at most $\binom{2dN}v$ ways in a fixed ordering. Omitted components can be rooted in a fixed set of at most $C(J+1)$ ends. Connected subsets of size $j$ through an end have at most $C^j$ choices, by a doubled spanning tree walk in the bounded degree graph. Including the size choices costs at most $C^{2k}2^{C(J+1)}$ beyond the first choices. For given endpoint sets with $k_i$ arrows of each colour, the probability of matching the sets is $\prod_i\binom N{k_i}^{-1}\le(k/N)^k$. Summing over $v\le(1-\epsilon)k$ gives a bound
$2^{C(J+1)}(C'(k/N)^\epsilon)^k$.
These bounds sum to $o(1)$ at fixed $J$ for small $\delta$. The expected number of short sites is bounded, so then let $J$ increase.

If fewer than $\eta k$ arrows enter on lowering the threshold, at most $C\eta k$ retained components are near a new end. In the remaining components, singletons are impossible. The sole end would contribute a translate of a nonzero polynomial column to $QY-LX$, with all other terms there of size $O(u/A+cu)$. In pairs the two translates must be proportional, since independent pairs have bounded left inverses from a finite list. Choose $A$ large and $c$ small. Two $Y$ ends cannot pair. Different colours have disjoint coordinates and distinct translates of $Q$ on these intervals are independent. An $X$ end of colour $j$ paired with a $Y$ end of colour $i$ requires the whole column $K_{\cdot j}$ to be a monomial times a scalar multiple of the $i$th coordinate vector.

All but $O((\epsilon+\eta)k)$ ends therefore occur in such mixed pairs. Indeed the retained components consume at least $2(1-\epsilon)k-O(\eta k)$ ends. This leaves only $O((\epsilon+\eta)k)$ ends in omitted components, exceptional components or components of size at least three, since $j\le3(j-2)$ for $j\ge3$. Equal numbers of the two kinds of ends bound the number of pairs of two $X$ ends as well. If such counts were possible for arbitrarily small $\epsilon,\eta$, a limiting vector of normalized colour counts would be a probability supported on the single-monomial columns and invariant under their transitions $j\mapsto i$. This would give a closed cycle of such columns, contrary to strong connectivity and branching.
\end{proof}
\section{Entropy and atomic directions}\label{p43:sec3}
Read the labels from a uniform site along $\sigma$ in both directions. The resulting empirical process is stationary. Write $Z$ for forward shift, $H$ for Shannon entropy and $h$ for entropy rate, the limit of block entropy divided by block length.

\begin{lemma}\label{p43:entropy}
On events of probability tending to one, every sequence of labellings $V,W=\Pi V$, allowing vector labels in each colour, has the following property in every subsequential weak process limit. For every finite or countable Borel quantization of finite one-site entropy, the same for the two labels in each colour,
\begin{equation}\label{p43:rate}
                h(V,W)\ge\sum_i H(V_i(0))
\end{equation}
for the quantized process. If in the limit $Q(Z)W=L(Z)V$ for a nonzero scalar Laurent polynomial $Q$ and Laurent matrix $L$, and the labels have a finite positive moment, the law of every finite collection of distinct input labels is absolutely continuous with respect to the product of its marginals.
\end{lemma}
\begin{proof}\pf{entropy}
Fix a finite alphabet and a window length $l$. For a prescribed empirical joint window law $\lambda$ there are at most $\exp(NH(\lambda)/l+o(N))$ arrays. Indeed take a uniform array of this type. On cycles of length at least $l$ every coordinate is covered $l$ times by the windows. The chain rule and conditioning bound total entropy there by the sum of the window entropies divided by $l$. Short sites cost $o(N)$ with high probability. Concavity bounds the sum by $NH(\lambda)$. Given $\sigma$, matching the two arrays has probability $\prod_i M(\mu_i)^{-1}$, where $\mu_i$ is the common marginal and $M(\mu)=N!/\prod_a(N\mu(a))!$. Unequal marginals are impossible. Stirling's formula and the polynomial number of types give the bound \eqref{p43:rate} for block entropy divided by $l$ up to $o(1)$. A diagonal choice handles all fixed lengths and alphabets. Pass to limits first on continuity sets and then approximate Borel partitions in the one-site laws. Coarsening gives the countable version.

For a square grid of mesh $\rho$ on real and imaginary coordinates, use subscript $\rho$ for cell labels. Their one-site entropy is finite by the moment bound. We have
\[
  \sum_i H(V_{i,\rho}(0))-h(V_\rho)
      \le h(V_\rho,W_\rho)-h(V_\rho)\le C .
\]
Indeed solve the finite recurrence for its last output using earlier outputs and the needed inputs. Given their cells, the result lies in a bounded number of cells independently of $\rho$. The initial and boundary terms cost bounded entropy for fixed mesh and vanish on division by the interval length. Thus on $l$ sites the relative entropy of the input from its product is at most $l C$. Refine dyadic grids to obtain the assertion by monotonicity of relative entropy, or its binary bound on approximating sets. This argument needs no restriction on the roots of $Q$.
\end{proof}

For a scalar random variable, the event of taking an atomic value means membership in its countable set of atoms. For a pair $(v_1,v_2)$ the direction $c$ refers to the functional $v_1+c v_2$.

\begin{lemma}\label{p43:slope}
Suppose the conclusions of Lemma~\ref{p43:entropy} hold and the input and output labels have equal marginals in each colour.
\begin{enumerate}
\item For scalar labels satisfying $W=K(Z)V$, if any marginal has an atom, all are purely atomic and the input coordinates at all positions and colours are independent.
\item For paired labels with both scalar marginals atomless, suppose
\[
 W^{(1)}=K(Z)V^{(1)},\qquad W^{(2)}=J(Z)V^{(2)}
\]
after clearing scalar denominators, where $J$ is any rational matrix. If any nonzero linear functional of a label has an atom, there are nonzero constants $c_i$ such that
\begin{equation}\label{p43:identity}
                      c_iJ_{ij}=K_{ij}c_j\quad\text{for all }i,j.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}\pf{slope}
We first explain the elimination used in both assertions. For an output functional in colour $i$, let $R_j(w)$ be its rational row on input colour $j$. For scalar labels it is $K_{ij}$, and for pairs it is $(K_{ij},cJ_{ij})$. Let $E$ be the random set of times when the output functional takes an atomic value. For any finite set of integer times $A$, the Laurent polynomials $p$ supported there and divisible by a common clearing denominator have codimension bounded by a fixed $D_0$ in the space supported on $A$. This follows by reduction modulo the denominator after removing its monomial factor. Choose a basis by elimination in increasing order, with distinct initial degrees.

If $A\subset E$, each resulting $p(Z)$ applied to the output at zero takes a value in a fixed countable set. The same is true of the corresponding finite sum of input functionals from $p R_j$. Hence each nonzero term, grouped by input site and colour, takes an atomic value on this event almost surely. Under the product measure this follows by fixing all the other labels, and Lemma~\ref{p43:entropy} transfers the implication. The choices made for all finite $A$ give only countably many tests. If $R_j$ has initial power $m$ at zero with coefficient $v\ne0$, take $A=E\cap[1,l]$. At each initial degree $k$ of the chosen basis the term at $k+m$ in colour $j$ tests precisely $v$, up to scale. There are at most $D_0$ missed positions. Taking expectations and using stationarity gives
\begin{equation}\label{p43:inc}
           E+m\subset\{k:v V_j(k)\text{ takes an atomic value}\}
                      \quad\text{almost surely}.
\end{equation}
All expansions in this argument are formal at zero.

In the scalar case the probabilities in \eqref{p43:inc} coincide by strong connectivity. Thus the inclusions are equalities. In the paired case distinct directions with positive atomic probability have disjoint atomic events up to null sets. Two such events together would make the pair belong to a countable set. Thus if any direction has positive probability there is a largest probability $p>0$ across all colours and directions, achieved in finitely many directions. They are mixed directions since both marginals are atomless. For an output direction attaining the maximum, each nonzero row $R_j$ must have a mixed initial coefficient by \eqref{p43:inc}. In particular $K_{ij}$ and $J_{ij}$ have the same order there. Along each edge of $K$ the output direction gives a maximizing input direction by multiplication by the ratio of the two initial coefficients of $J_{ij}$ and $K_{ij}$. The probability in \eqref{p43:inc} is $p$ on each side. Strong connectivity reaches every colour and these maps between finite sets are bijective, since they are injective along every edge. An additional edge of $J$ alone would violate atomlessness.

In both cases label the maximizing atomic events, with one additional symbol for their complement. In the scalar case take the single atomic event and its complement. The output symbols are fixed shifts and relabellings of input symbols by the equalities in \eqref{p43:inc}, choosing one incident edge in each row. Apply \eqref{p43:rate} to these finite partitions. The joint entropy rate equals the input rate, so every input block has maximal entropy. The symbols are independent over sites and colours. In particular the successive symbols within any one output colour are independent as well.

For pairs, all coefficients of $R_j$ must be proportional to its initial vector $v$. Otherwise take the first coefficient outside that line, at $m+q$. At a pivot $k$ of $p$ the coefficient at $k+m+q$ of $pR_j$ lies outside that line as well. If both $k$ and $k+q$ belong to $E$, the input at $k+m+q$ has two independent atomic functionals, by \eqref{p43:inc} and the new test. This is a null event. The expected number of such pairs in $[1,l]$ is $(l-q)p^2$ for $l>q$, whereas at most $D_0$ pivots can be missing. This proves proportionality.

It remains to see that the common probability is one. Two different incoming colours in a row would give equal indicators on independent input labels, forcing this conclusion. Otherwise there is a nonmonomial entry. Take its first two powers $m,m+q$ at zero. If $k\in E$ is a pivot and $k+q\notin E$, the coefficient of $p$ at $k+q$ vanishes. Thus the test at $k+m+q$ is a nonzero multiple of the original input functional, contrary to equality in \eqref{p43:inc}. Again stationarity and the bounded number of missed pivots give $p(1-p)=0$. In the paired case the maximizing direction in each colour is now unique, and proportionality gives \eqref{p43:identity}.

In the scalar case, $K$ has no circle poles and the equation is interpreted via its absolutely summable Laurent series. Conditional on the entire quantized input, the possible values of the output tuple lie in a disk of radius $C\rho$. More precisely its coordinates have diameter at most $C\rho$ by absolute summability. The entropy rate difference is at most $H(W_\rho(0)\mid (V_\rho(k))_{k\in\Z})$, by conditioning on growing windows and omitting boundary sites. For a finite set of output tuples of mass at least $1-\epsilon$ the disk contains at most one of them for small mesh. Hence the conditional entropy is at most the binary entropy of $\epsilon$ plus $C'\epsilon$ for $0<\epsilon<1/2$. The relative entropy bound in Lemma~\ref{p43:entropy} now tends to zero on each fixed input block. This proves independence.
\end{proof}

\begin{lemma}\label{p43:deficient}
Let $V=(A,B')$ and $W=(A',B)$ be matched stationary labels with the entropy inequality \eqref{p43:rate}, finite positive moments and atomless scalar marginals. Suppose
\[
                    A'=K(Z)A,\qquad B'=K^\sharp(Z)B .
\]
If a nonzero linear functional of a pair has an atom, $K$ has full rational rank.
\end{lemma}
\begin{proof}\pf{deficient}
We condition on the entire process $B$. Then $B'$ is fixed. For any finite collection of positions and colours, the conditional law of the corresponding $A_j(k)$ is absolutely continuous with respect to the product of the single-site laws
\begin{equation}\label{p43:condprod}
             \mathop{\bigotimes}_{j,k}
                   \mathcal L(A_j(k)\mid B'_j(k)).
\end{equation}
The conditioning on the right is only on the indicated scalar at its own site. This distinction allows us to use the estimate when the second equation loses rank.

To prove the assertion quantize the first coordinates at mesh $\rho$ and the second at mesh $\delta$. All entropies of single cells as random labels are finite. Given the cells of $A,B$ on the whole line, those of $A',B'$ have at most a bounded number of possibilities per site by absolute summability, independently of the two meshes. The bound on conditional entropy rate follows by conditioning on growing finite windows as in Lemma~\ref{p43:slope}. By \eqref{p43:rate} and equality of the single-site pair laws,
\begin{align*}
 \sum_j \big(H(B_{j,\delta}(0))+
 H(A_{j,\rho}(0)\mid B'_{j,\delta}(0))\big)
   &\le h(A_\rho,B_\delta)+C .
\end{align*}
Subtract the sum of the entropies of $B_{j,\delta}(0)$, which dominates $h(B_\delta)$. For any $l$ and any finite window $F$,
\[
 h(A_\rho,B_\delta)-h(B_\delta)
 \le l^{-1}H(A_\rho[1,l]\mid B_\delta[F]).
\]
Indeed split a long interval into blocks of length $l$ and condition each block on the corresponding translate of $F$, discarding boundary errors. Refine $\delta$ dyadically and then exhaust the line by $F$. The relative entropy of the joint law of $B,A_\rho[1,l]$ from the law obtained by retaining $B$ and using \eqref{p43:condprod} on this block is at most $lC$. Here the cross entropy is the sum of the single-site conditional entropies because $B'$ is a function of $B$. Refining $\rho$ now proves the claimed absolute continuity, by monotonicity and convergence of relative entropy on increasing partitions.

Mark an output at $(i,k)$ when $A'_i(k)$ is an atom of its conditional law given $B_i(k)$. Mark an input analogously for $A_j(k)$ given $B'_j(k)$. These events are Borel up to completion, since the mass at the sampled point is the limit of the masses of shrinking balls for a regular conditional law. An atom of a mixed linear functional gives positive marking probability in its colour.

Apply the scalar elimination in the proof of Lemma~\ref{p43:slope} conditionally on $B$. On any prescribed finite set of marked outputs the first coordinates there range over a countable set depending on $B$. By \eqref{p43:condprod} every nonzero term of each test must be marked at its input, since under the product law a non-atomic term cannot enter a prescribed countable sum with positive probability. Consequently \eqref{p43:inc} holds for the marks along every edge. Their probabilities agree by strong connectivity, so the inclusions are equalities. The mark of a pair is the same function at both ends by equality of the pair laws. Applying \eqref{p43:rate} to these binary labels gives independent input marks. Two incoming colours or the first two powers of a nonmonomial entry force the common probability to be one, exactly by the two pivot tests in Lemma~\ref{p43:slope}.

If $K$ were deficient, a nonzero Laurent polynomial row annihilating $K$ would give a finite nontrivial linear relation between distinct $A'_i(k)$. Each of these belongs almost surely to a countable set depending only on $B_i(k)$. The joint law of the indicated $B$ labels is absolutely continuous with respect to the product of its marginals, by Lemma~\ref{p43:entropy} applied to $B,B'$ with the matching reversed. Under that product a relation is impossible. Indeed fix all but one label with nonzero coefficient. Its allowed first coordinates would have to meet a fixed countable set. For each fixed value $v$ the chance that the conditional atom set contains $v$ is zero, since $\Prb(A'_i(k)=v)=0$. This argument uses only countably many choices after conditioning. The conditional atoms may, for instance, be listed measurably by mapping the scalar space into $[0,1]$ by a Borel isomorphism and testing the quantiles at rational probabilities. This contradiction proves the lemma.
\end{proof}
\section{The two responses to a switch}\label{p43:sec4}
Call a set of sites prescribed if its size is bounded and it is chosen independently of the permutations. Two prescribed sets used in different applications may be dependent on each other.
\begin{proposition}\label{p43:single}
For some $a_0$ and with probability tending to one, every unit vector $X$ with $\|BX\|_\infty\le N^{-a_0}$ off prescribed sites satisfies
\[
        \max_i\sup_z N^{-1}\#\{v:|X_i(v)-z|\le N^{-a_0}\}=o(1).
\]
The same assertion holds for $B^t$ and its prescribed sites.
\end{proposition}
\begin{proof}\pf{single}
Choose $0<\beta<1$ with $A^\beta<1+\eta$ in Lemma~\ref{p43:spread}. Maximize $u^\beta |E_u|$ at $u=l$. The largest entry has modulus at least $(dN)^{-1/2}$, so $l\ge(dN)^{-1/2-1/\beta}$. Take $a_0>2+1/\beta$. By growth $|E_l|>\delta N$. Divide by $l$. The marginal tails above $R\ge1$ are at most $dR^{-\beta}$. If the conclusion fails along a sequence on the stated events, extract a stationary limit of the normalized $X,\Pi X$. It has a nonzero marginal since positive mass remains at modulus at least one, and an atom by the offending disks and tightness. The polynomial equation $Q(Z)W=L(Z)V$ passes to the limit because the exceptions have vanishing density. The Laurent inverse of $Q$ acts absolutely almost surely by exponential decay and the finite moments of orders $0<\gamma<\beta$. Thus $W=K(Z)V$ and Lemma~\ref{p43:slope} applies.

The maximal point masses cannot increase along an edge by independence of the inputs. They are therefore equal to a common $p>0$. If $p<1$, a sum of two independent contributions of maximal mass $p$ can have maximal mass $p$ only if both are uniform on $1/p$ points. Indeed each support must fit into a translate of the maximizing set of the other, by conditioning. Three nonconstant contributions are impossible. The first pair must already have maximal mass $p$, but its support has at least $2/p-1$ points by projecting finite sets onto a generic real line, precluding equality with the third. This also excludes infinitely many contributions. A branching row therefore has finite support, and finiteness passes to its inputs and then to all colours by connectivity. Support sizes cannot decrease along an edge and increase strictly at a branching row, a contradiction. Thus $p=1$. The resulting constant vector is fixed by $K(1)$, hence zero. This contradicts the nonzero marginal. Transposition uses inverse permutations and $K^\sharp$ satisfying the same hypotheses.
\end{proof}

In colour $i$ put $a_{vw}=e_{v,i}-e_{w,i}$ and $b_{vw}=\Pi^t a_{vw}$. When $B$ is invertible put $G=B^{-1}$ and $H=\Pi G$.
\begin{proposition}\label{p43:pairtest}
Suppose \eqref{p43:ob} fails. For a uniform ordered pair of distinct sites $v,w$ in a fixed colour, with probability tending to one either $B$ is singular or $R=(H+H^t)a_{vw}$ satisfies
\[
             \max_j\sup_z N^{-1}\#\{u: |R_j(u)-z|\le N^{-a_2}\}=o(1)
\]
for a fixed $a_2$.
\end{proposition}
\begin{proof}\pf{pairtest}
Set $X=Ga_{vw}$ and $Y=G^t b_{vw}$. The sites of $a_{vw}$ are prescribed for the first system. The image pair of sites of $b_{vw}$ is uniform and independent of the permutations as a tuple of random variables, hence prescribed for the second system. This uses the uniform choice of $v,w$. Intersect the two events of Lemma~\ref{p43:spread}.

Normalize both vectors by the larger of their two maximizing scales in the proof of Proposition~\ref{p43:single}, taken before any division by their norms. Each norm is at least $\sqrt2/\|B\|$, bounded below uniformly since $K$ has no circle poles. The common scale therefore has the same polynomial lower bound up to constants. Each vector has the preceding tail bound after normalization, and at least one has positive mass away from zero. Use $a_2>2+1/\beta$, with $\beta$ chosen for both growth estimates. In a subsequential limit form the labels
\[
        V=(X,\Pi^tY),\qquad W=(\Pi X,Y)
\]
using the normalized values. They match by $\Pi$. Each of the scalar systems separately has either the zero process or only atomless marginals, by the argument of Proposition~\ref{p43:single}. If only one is nonzero, $W^{(1)}+W^{(2)}$ is atomless in every colour.

If both are nonzero, the two limiting equations are
\[
              W^{(1)}=K(Z)V^{(1)},\qquad
              V^{(2)}=K^\sharp(Z)W^{(2)}
\]
after clearing denominators. If a mixed functional has an atom, Lemma~\ref{p43:deficient} gives full rational rank. Multiplication by the adjugate then gives the recurrence needed in Lemma~\ref{p43:entropy} for $J=(K^\sharp)^{-1}$. Even zeros of $\det K$ on the circle cause no difficulty here. An atom of $W^{(1)}+W^{(2)}$ would give \eqref{p43:identity} by Lemma~\ref{p43:slope}, hence \eqref{p43:ob} with $D=\diag(c_i^{-1})$. Since $R=\Pi X+Y$ before normalization, an offending sequence of disks would give such an atom by tightness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p43:fixed}]\pf{fixed}
Switch two images in a fixed colour at a uniform ordered pair of distinct sites. Write $a=a_{vw}$ and $b=b_{vw}$, so $B'=B-ab^t$. Use a least right singular vector $v_0$ of $B$ and a least left singular vector $w_0$ of $B'$ with measurable tie rules. Then
\[
       |w_0^* a|\,|b^t v_0|\le s_1(B)+s_1(B').
\]
For $a_1>2a_0+2$ the probability that both minima are at most $N^{-a_1}$ tends to zero. Indeed apply Proposition~\ref{p43:single} first conditional on the original permutations for the right vector and then on the switched ones for the conjugate of the left vector. The tested pair is uniform in either conditioning. The bound on $s_2$ follows since $s_1(B')\le s_2(B)$.

If \eqref{p43:ob} holds, $O$ preserves the symmetric form with matrix $D\otimes I_N$. Thus $\det O=\pm1$ with equiprobable signs by permutation parity. On the sign different from $(-1)^{dN}$ it has eigenvalue one by reciprocal pairing. A switch interchanges the signs. The preceding joint bound proves the assertions on both signs.

Now suppose \eqref{p43:ob} fails. For $s_1(B)>N^{-a_1}$ the inverse formula gives
\[
    \|(B')^{-1}\|\le N^{a_1}
                  +\frac{2N^{2a_1}}{|1-b^tGa|},
\]
with the zero denominator corresponding to singularity. It suffices to exclude with high probability for a random pair
\[
           |1-a_{vw}^tH a_{vw}|\le N^{-a_2-2}.
\]
Indeed then use the joint bound and invariance under switching, taking the desired exponent larger than $2a_1+a_2+3$.

Condition on the permutations and mark all distinct ordered pairs satisfying this inequality when $B$ is invertible. If their density in the full square is $p$, four independent sites $x_0,x_1,y_0,y_1$ have all four cross pairs marked with probability at least $p^4$. This follows by applying Cauchy--Schwarz to the fraction of common neighbours and then to the degrees. Coincidences cost $O(1/N)$. Taking differences in both indices yields
\[
    |a_{y_1 y_0}^t(H+H^t)a_{x_1 x_0}|\le4 N^{-a_2-2}.
\]
By Proposition~\ref{p43:pairtest} applied to the first pair and uniform sampling of the second pair, this has probability $o(1)$ on invertibility. Hence $\E p^4=o(1)$ as required.
\end{proof}
\section{Fixed logarithms and feedback}\label{p43:sec5}
Write $\D$ for the Fuglede--Kadison determinant with ordinary matrix trace times the group trace, including the kernel. In the free model take free Haar unitaries $s,p_i$, with $\pi=\diag(p_i)$. On finite matrices $D^+$ denotes the product of positive singular values with multiplicities.

\begin{maintheorem}\label{p43:log}
Under the hypotheses of Theorem~\ref{p43:fixed}, including the case \eqref{p43:ob},
\[
                N^{-1}\log D^+(B)\ \longrightarrow\
                     \log\D(\pi-K(s))\quad\text{in probability}.
\]
The limit is nonnegative. Without \eqref{p43:ob} one may take the absolute determinant on the left.
\end{maintheorem}
\begin{proof}\pf{log}
The function $\log\D(I-z\pi^{-1}K(s))$ is subharmonic by the Brown potential formula \cite{b43-hs} and inversion of the scalar parameter, with the regular value zero at the origin. It is radial by rotation of the free letters, hence nonnegative. This proves free injectivity. Clear a scalar Laurent denominator $Q$ with no circle zeros, writing $T=Q(S)B$. The free version of this group polynomial matrix has singular mass at most $C h^\gamma$ on $[0,h]$ for some $\gamma>0$ by Sauer \cite[Section 3]{b43-sau}. Multiplication by $Q$ and its bounded inverse preserves power bounds.

We detail the finite approximation used to integrate down to polynomial scales. Write $\nu_N,\nu$ for the normalized spectral laws of the Hermitian dilations of $T$ and its free counterpart, supported in $[-M_0,M_0]$. For any polynomial $f$ of degree $l\ge1$, with supremum norm there,
\begin{equation}\label{p43:compare}
        \left|\E\int f\,d\nu_N-\int f\,d\nu\right|
                   \le C l^4\|f\|_\infty/N .
\end{equation}
In the interpolation argument of \cite[Lemma 7.1]{b43-hh} use word length $L=O(l)$, including the common letter. Each trace pattern of a walk with $v$ distinct sites and $h_i$ distinct consistent matches in each colour, including $\sigma$, has factor
$(N)_v/(N\prod_i(N)_{h_i})$
in falling factorials. Connectivity gives $v\le1+\sum h_i$. Consequently for $N>L$ the difference in \eqref{p43:compare} before taking absolute values is $P(1/N)/R(1/N)$ where
\[
          R(x)=\prod_{i=0}^d\prod_{j=0}^{L-1}(1-jx),
        \qquad \deg P\le (d+1)L,\qquad P(0)=0 .
\]
The zero follows also by exposing a fixed reduced nonempty word. The chance of any repeat from a given start is $O_L(1/N)$, so its normalized trace tends to zero in mean absolute value. This proves moment convergence in probability.

On $[0,1/n_0]$ with $n_0=\lceil C_4 l^2\rceil$ and $C_4$ large, $1/2\le R\le1$. On the reciprocal integer grid $|P|\le 2\|f\|_\infty$. Its mesh is at most $1/n_0^2$. Markov's inequality bounds the derivative by $2n_0((d+1)L)^2$ times the supremum of $|P|$ on the interval. Taking $C_4$ large absorbs the interpolation error, giving $\sup |P|\le4\|f\|_\infty$. Apply the derivative bound from zero. Smaller $N$ satisfy \eqref{p43:compare} by the trivial bound.

Apply \eqref{p43:compare} to the Bernstein polynomial of degree $\lfloor N^{1/8}\rfloor$ of a cutoff equal to one on $[-h,h]$ and falling linearly to zero at $\pm 2h$. The uniform error is $O(1/(h\sqrt l))$ by the binomial variance. Since $s_j(T)\le\|Q(S)\|s_j(B)$, adjusting constants gives
\[
  \E\,\frac{\#\{j:s_j(B)\le h\}}{dN}
           \le C(h^\gamma+N^{-1/32}),\qquad N^{-1/32}\le h\le1.
\]
The singular laws of $B$ converge weakly in probability by moment convergence and uniform Laurent approximation of $K$ on the circle. Integrating the last estimate against $dh/h$ up to a fixed small cutoff and using monotonicity below $N^{-1/32}$ gives convergence of the normalized logarithm clipped below at $N^{-a}$ for any fixed $a>0$. Indeed the remaining length in logarithmic scale is at most $a\log N$ and the mass at $N^{-1/32}$ decays by a power. By Theorem~\ref{p43:fixed}, the sum omitting just the smallest singular value, divided by $dN$, therefore converges in probability to the free logarithm with normalized trace.
Take the clipping exponent at least as large as the one in Theorem~\ref{p43:fixed}. With probability tending to one, the smallest singular value is either zero or above that scale. Its contribution to the omitted-kernel logarithm divided by $N$ is then $O((1+\log N)/N)$. This proves the theorem.
\end{proof}

For a rational matrix $C$ with no circle poles let $E_N$ be the event that $\Pi-C(S)$ is invertible. Decompose the graph into strongly connected components. Ignore singleton components without a loop. A component without branching is a cycle of scalar Laurent monomials. Denote by $c$ the product of their scalar coefficients, omitting the powers of the variable.

\begin{maintheorem}\label{p43:feedback}
If $\det(I-C(1))=0$ or a cycle as above has $c$ a root of unity, then $\Prb(E_N)\to0$. In all other cases let $q$ be the number of branching diagonal blocks of $C$ satisfying \eqref{p43:ob}. Then
\[
                            \Prb(E_N)\longrightarrow 2^{-q}.
\]
Let $D_0,V,W,C$ have respective sizes $b\times b,b\times d,d\times b,d\times d$, with arbitrary complex rational entries without circle poles. Whenever $\lim\Prb(E_N)>0$, condition on $E_N$. The empirical eigenvalue law of
\[
            X_N=D_0(S)+V(S)(\Pi-C(S))^{-1}W(S)
\]
converges weakly in probability to Brown measure of the corresponding affiliated operator at $s,p_i$. In particular there is unconditional convergence when the probability tends to one, with any convention on the singular event.
\end{maintheorem}
Here Brown measure uses matrix trace divided by $b$. Neither the ranks of the rational matrices nor their values at varying spectral parameters require a separate test.

\begin{proof}\pf{feedback}
A constant kernel is deterministic. For a monomial cycle, elimination up to unitary factors gives $I-cU$ with $U$ uniform conditional on $S$, since each private letter occurs once. If $c$ has order $k$, a permutation cycle of length divisible by $k$ gives singularity. The number of such cycles of length at most $N/2$ has mean $\sum_{jk\le N/2}1/(jk)$ and variance equal to that mean, by counting disjoint cycles, so it is positive with probability tending to one. Otherwise $I-cU$ is always invertible. For each obstructed branching block Theorem~\ref{p43:fixed} identifies invertibility up to a vanishing error by a sign that is fair conditional on $S$. The signs are independent conditional on $S$ by disjointness of the private letters. Block triangularity proves the probability assertion.

For the rest work on $E_N$ of probability bounded below. Put
\[
 T_N(z)=\begin{pmatrix}zI-D_0(S)&V(S)\\W(S)&\Pi-C(S)\end{pmatrix},
 \qquad K_z=C+W(zI-D_0)^{-1}V .
\]
For almost every $z$ the corner $zI-D_0$ is invertible throughout the circle. The excluded set has area zero since the algebraic equation at each circle point has finitely many roots and the projection is semialgebraic of dimension at most one. Also $I-K_z(1)$ is generically invertible by evaluation at infinity. Outside a countable set, on $E_N$ all the matrices $T_N(z)$ are invertible simultaneously over all finite samples and sizes. Indeed their determinants are polynomials with nonzero leading coefficient on this event. Hence in the elimination using the first corner every diagonal block of $\Pi-K_z(S)$ is invertible.

For almost every $z$ the graph of $K_z$ and the distinction between monomials and other entries are constant. This follows by clearing denominators in the two variables, since the possible monomial exponents are bounded by the degrees. Every branching diagonal block now gives ordinary log determinant convergence on $E_N$ by Theorem~\ref{p43:log}. Convergence in probability survives conditioning on events of probability bounded below, and here omission of the kernel changes nothing. A monomial cycle in $K_z$ gives the determinant in absolute value of $I-c(z)U$, where $c(z)$ is rational and $U$ is independent of $z$. For $|c(z)|\ne1$ circle moment convergence proves the desired limit, because the logarithm is continuous. The free product word is Haar.

There is one case where the finite logarithm need not be estimated. If $|c(z)|=1$ on a set of positive area, $c(z)$ is constant by analyticity. Each edge has a nonzero limit at infinity since every coefficient has finite limit there and the product is nonzero. The same cycle is therefore a diagonal block of $C$, because the graph of $C$ is a subgraph of the generic graph. With exactly the same permutation product its determinant cancels in the ratio
\begin{equation}\label{p43:cancel}
 \frac{|\det T_N(z)|}{|\det(\Pi-C(S))|}
                =|\det(zI-X_N)|.
\end{equation}
Other unit-modulus cycles in $C$ need not persist. Their determinants are independent of $z$. We treat them by allowing an additive constant in the potential.

Specifically let $a_N$ be the product of the absolute determinants of the persistent unit-modulus cycles just identified, with empty product one. On $E_N$ it is positive. The functions
\[
            u_N(z)=N^{-1}\log\big(|\det T_N(z)|/a_N\big)
\]
converge in conditional probability for almost every $z$ to
\[
            \log\D(zI-D_0(s))+\log\D(\pi-K_z(s)).
\]
Indeed the cancelled free factors have logarithm zero by the circle integral. The remaining factors were handled above. Free elimination and block triangularity use affiliated inverses with integrable positive logarithm \cite[Propositions 2.5 and 2.6]{b43-hs}. The radial argument in Theorem~\ref{p43:log} gives $\D(\pi-C(s))\ge1$ and likewise for $K_z$. Elimination in the other order writes the limit as $\log\D(\pi-C(s))+\log\D(zI-X)$ for the free $X$. This is a constant plus $b$ times the Brown potential by \cite[Theorem 2.7]{b43-hs}.

On a large circle the first elimination, after removal of the persistent blocks, gives a uniform upper bound for $u_N$ since the resolvents of $D_0(S)$ are bounded there. The bound extends from generic points by continuity of the polynomial modulus and to the interior by the maximum principle.

From any subsequence extract one converging almost everywhere almost surely. Indeed couple the conditional laws, integrate the probabilities of errors on disks and select summable errors on an exhaustion. Factoring the polynomial gives
\[
       u_N(z)=c_N+\frac1N\sum_{j=1}^{bN}
            \log\frac{|z-\xi_j|}{\max(1,|\xi_j|)} .
\]
Each logarithmic summand has mean zero on the unit circle by Jensen's formula. On $|z|\le R$ its upper bound and $L^2$ norm are uniform in $\xi_j$, by splitting at $|\xi_j|=2R+2$. The circle mean bounds $c_N$ above, and evaluation at a point of finite convergence bounds it below. Hence $u_N$ converges in $L^1_{\rm loc}$. Applying $\Delta_z/(2\pi b)$ and \eqref{p43:cancel} gives vague convergence of the eigenvalue measures. The limit has mass one, giving weak convergence.
\end{proof}

For instance the unperturbed permutations give the law of
\[
                    s+(p-1-s)^{-1}.
\]
Here $C(w)=1+w$ and $K_z(w)=1+w+(z-w)^{-1}$. The values at $w=1$ exclude \eqref{p43:ob} except at finitely many shifts. The inverse is unbounded in the free model. Indeed $p^{-1}(1+s)$ is $R$-diagonal, its outer spectral radius is $\sqrt2$ and its inner radius is zero since $(1+s)^{-1}$ is not square integrable \cite{b43-hl}. Thus one belongs to its spectrum. The paired test is also useful for a matrix of constants with unrestricted complex entries. It involves one diagonal form over $\C$, with no arithmetic restriction on the entries.

In particular every strictly triangular $C$ gives the unconditioned conclusion. This includes Laurent polynomial realizations with shared paths from Part~III. At the other extreme a scalar cycle with constant coefficient $c$ of modulus one and infinite order needs no Diophantine estimate. For example, for $D_0=0$ and $V=W=1$ the eigenvalues are $(\zeta-c)^{-1}$ for the permutation eigenvalues $\zeta$. Their limiting law exists even if one of the individual eigenvalues is extremely large.

\section{Poles on the circle}\label{p43:sec6}

\begin{maintheorem}\label{p43:poles}
Theorems~\ref{p43:fixed} and \ref{p43:feedback} hold for rational data without poles at roots of unity. In particular the eigenvalue conclusion needs no bound on the growth of the norm of any input matrix. If evaluation of each input entry at $S$ is required, a pole at a root of unity makes the probability of defined evaluation tend to zero.
\end{maintheorem}
\begin{proof}\pf{poles}
The last assertion follows by counting cycles as before. We first give the changes needed for switching, then prove convergence of a polynomial determinant with the poles cleared.

\subsection*{The scalar equation}
For a scalar common denominator $Q$ of $K$ and $L=QK$ we work throughout with the recurrence
\[
                          Q(Z)W=L(Z)V .
\]
Take $Q$ without zeros at roots of unity. The proof of Lemma~\ref{p43:spread} uses this polynomial equation alone. In particular the growth estimate holds when the residual in the cleared equation is at most $cu$ except in fixed-radius neighbourhoods of prescribed sites. The counting proof just enlarges the set of possible omitted roots. Lemma~\ref{p43:entropy} and the elimination by pivots in Lemma~\ref{p43:slope} also use just the recurrence.

If a scalar marginal has an atom, the same tests therefore force pure atomicity. Independence follows by conditioning on the preceding output cells needed by the recurrence and on the finitely many input cells. Given these cells, the next output lies in a set of diameter $O(\rho)$ regardless of the locations of the zeros. For any finite set of output tuples of mass at least $1-\epsilon$, at most one point in it is possible for small mesh. Thus the entropy cost per step is at most the binary entropy of $\epsilon$ plus $C\epsilon$. Initial and boundary terms disappear on taking rates. The last relative entropy argument of Lemma~\ref{p43:slope} proves independence.

If one colour is deterministic, the equation for that row and independence force every incident input colour to be deterministic. Indeed a nonzero coefficient of an independent nonconstant variable cannot occur in a deterministic finite sum. Connectivity and $I-K(1)$ exclude a nonzero such process. Suppose now that all colours are nonconstant and $K$ has a pole $\lambda$ on the circle. In a row with a pole take $Q$ minimal for that row. Then some $L_j(\lambda)\ne0$. We justify the use of this reduced equation. The difference between its sides is killed by a nonzero polynomial in $Z$, so it is a finite sum of random harmonics $\mu^k D_\mu$, $|\mu|=1$. Indeed the two-sided recurrence has the usual exponential polynomial solutions after removing any monomial factor. Stationarity of the initial vector makes its law invariant under the invertible companion matrix. Recurrence of almost every vector for this finite invariant measure rules out expanding and contracting components and all nonconstant Jordan terms.

Multiply the reduced equation at $k$ by $\lambda^{-k}$ and sum over $1\le k\le n$, subtracting the sum over $n<k\le2n$. On the left $Q(\lambda)=0$, so only a bounded number of boundary terms remain, tight by stationarity. The extra harmonics give a tight family too, since the resonant one cancels. On the right, apart from tight boundary terms, we have the same difference of sums of
\[
                       \lambda^{-k}\sum_j L_j(\lambda)V_j(k).
\]
This is not tight. To see this, reveal all other variables and in one nonconstant colour reserve the two values of two atoms with positive probability. Split its law into a positive multiple of their fair coin and a remainder. With probability tending to one a positive fraction of the sites use fair coins. Project onto the real or imaginary axis, choosing one with a positive fraction of the differences bounded away from zero, and orient the coins to give positive increments there. In any interval shorter than that lower bound the subsets form an antichain. For $m$ coins it has probability at most $\binom{m}{\lfloor m/2\rfloor}2^{-m}$ by counting maximal chains. Cover a fixed disk by a bounded number of strips. Its probability tends to zero. This proves the contradiction. If there is no circle pole we already proved Proposition~\ref{p43:single}.

\subsection*{Both responses}
In Lemma~\ref{p43:deficient} condition on $(B,B')$ together, since the recurrence may leave a homogeneous solution. In the entropy calculation bound the joint rate above by $h(A_\rho,B_\delta,B'_\delta)+O(1)$ by solving forward for $A'$. Also $h(B_\delta,B'_\delta)\le h(B_\delta)+O(1)$ by solving for $B'$. Both constants are independent of mesh. Subtracting now gives exactly the bound for \eqref{p43:condprod} with the enlarged conditioning, with a different constant. For the last contradiction an annihilator of $K$ gives a relation on $A'$ after multiplication by $Q$. The remaining arguments are unchanged.

For the forced vectors in Proposition~\ref{p43:pairtest}, a uniform lower bound on their norms follows directly from the cleared equations. For example $\|Q(S)a_{vw}\|$ is bounded below with high probability, since the bounded translates of the two sites are distinct with high probability. The same argument uses the reversed denominator for $b_{vw}$. The normalized recurrence and the adjugate argument thus still apply. The rank-one inverse comparison in Theorem~\ref{p43:fixed} requires only a bound for the inverse on the good sample. This proves Theorem~\ref{p43:fixed} and the invertibility probability in Theorem~\ref{p43:feedback}.

\subsection*{A polynomial determinant}
Choose a matrix left fraction $K=U^{-1}L_0$ over the Laurent polynomials for which $[U\ L_0]$ has a Laurent polynomial right inverse. Indeed take a basis for the intersection of the rational row space of $[I\ K]$ with the free Laurent module. This is a direct summand since its quotient is torsion-free over a principal ideal domain. At any nonzero point where $K$ is regular, $U$ is invertible by the right inverse. Write
\[
                T=U(S)\Pi-L_0(S)=U(S)B .
\]
We claim that with high probability $s_1(T)$ is bounded below by a negative power of $N$ or is zero. In the unobstructed case the first alternative holds. To repeat the adjacent-switch argument, a unit right vector with $\|TX\|$ small satisfies the scalar cleared equation with comparably small error by multiplication by $\operatorname{adj} U(S)$, using $Q=\det U$. For a unit vector $y$ with $\|T^t y\|$ small put $Y=U(S)^t y$. Then
\[
             \Pi^t Y=L_0(S)^t y+T^t y .
\]
Consequently $\|Y\|$ is bounded below by the polynomial right inverse, and $Y$ satisfies the cleared transpose equation with comparably small error since $K(S)^t U(S)^t=L_0(S)^t$. The switch now subtracts $U(S)a b^t$, which tests exactly $Y$ on the left. The same proof bounds $s_2(T)$ and handles both signs. On invertibility the scalar denominator in the inverse comparison is still $1-b^t B^{-1}a$ since $T^{-1}U(S)=B^{-1}$. Its estimate is Proposition~\ref{p43:pairtest}, and $\|U(S)\|$ is bounded. This proves the claim.

The free $K(s)$ has integrable positive logarithm, by integration of rational functions on the circle. Radial subharmonicity for affiliated operators \cite[Theorem 2.7]{b43-hs} again gives $\log\D(\pi-K(s))\ge0$. Explicitly the Brown potential of $\pi^{-1}K(s)$ is radial and integration over circles gives the mean of $\log\max(1,|\xi|)$ at radius one. Thus the free polynomial $T$ is injective with positive determinant. The argument of Theorem~\ref{p43:log} applied directly to $T$ proves
\[
        N^{-1}\log D^+(T)\ \longrightarrow\
                      \log\D(U(s))+\log\D(\pi-K(s)).
\]
This form avoids estimating the distance of an individual pole to a root of unity.

\subsection*{The characteristic polynomial}
Return to $T_N(z)$ in Theorem~\ref{p43:feedback}. For each generic branching block of $K_z$ take the preceding fraction over the coefficient field $\C(z)$ in the variable $w$. The fraction identities and the polynomial right inverse persist outside finitely many exceptional $z$, by clearing all coefficient denominators. At any root of unity $w$, $K_z(w)$ is regular for all but finitely many $z$. Thus all the required evaluations are defined outside a countable set. A constant kernel of a generic block is excluded by $I-C(1)$, as before.

In the first Schur elimination replace the determinants of the branching blocks by their cleared versions and evaluate the monomial cycles as before. The remaining scalar factor, taken over the eigenvalues $\omega$ of $S$ with multiplicity, is the product of
\[
         h(z,\omega)=
   \frac{\det(zI-D_0(\omega))}{\prod_{\text{branching blocks}}\det U_z(\omega)} .
\]
Factor $h(z,w)=h_0(w)h_1(z,w)$ by extracting all factors $w-\alpha$ of numerator and denominator on the circle independent of $z$, with their signed multiplicities. None of these $\alpha$ are roots of unity by the generic evaluations just checked. For almost every $z$, $h_1(z,\cdot)$ has neither zeros nor poles on the circle. Indeed for any remaining polynomial factor, at each circle point the exceptional $z$ form a finite set. Projection of this semialgebraic incidence set has area zero. The logarithm for $h_1$ converges by circle moment convergence, and the circle integral of $\log|h_0|$ is zero.

In the definition of $u_N$ include $\prod_\omega |h_0(\omega)|$ in the divisor $a_N$. Thus the pointwise limit in conditional probability is the same free formula, by the cleared determinant result and multiplicativity. The graph argument for persistent cycles still applies since the limit at infinity is taken over $\C(w)$. To see local upper bounds, first choose a closed disk of positive radius avoiding the exceptional sets for $h_1$ and all coefficient denominators of the cleared blocks and monomial factors. Such a disk exists by the finite semialgebraic description. On it the remaining factors are bounded in modulus by $\exp(O(N))$ in product, by boundedness of the polynomial coefficients and of $h_1$. The estimate holds on the whole disk by continuity from generic points. Cauchy estimates on this disk for the normalized polynomial of degree $bN$ give the same type of bound on every fixed compact set. The local $L^1$ and Laplacian argument completes the proof.
\end{proof}

For example $X_N=(S-\alpha I)^{-1}+(\Pi-1-S)^{-1}$ in the scalar case has the asserted limit for every $\alpha$ on the circle of infinite order. Both free denominators have singular spectrum reaching zero. The two sources of large norm are controlled separately.
\par\endgroup

\begingroup
\piece{II}{Uniform shifts of random regular digraphs}{42}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p42:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p42:#1}, \hyperref[p42:proof:#1]{proof on p.~\pageref*{p42:proof:#1}}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\HH}{\mathsf H}
\newcommand{\KL}{\operatorname{D}}
\newcommand{\smin}{s_{\min}}
\section{Complex shifts}\label{p42:sec1}
Let $A$ be uniform among the $N$ by $N$ zero-one matrices with row and column sums $d$. We may require the diagonal to vanish. We also treat the configuration model, in which a uniform bijection between $dN$ row slots and $dN$ column slots gives the entries by counting matches. Put $E=\one^\perp$ for the orthogonal complement of the constant vectors. The subspace reduces $A$.

\begin{maintheorem}\label{p42:regular}
Fix $d\ge3$. For some finite $a=a(d)$,
\[
    \sup_{z\in\C}\Prb\{\smin((A-zI)|_E)\le N^{-a}\}=o(1).
\]
For $d=2$ the assertion holds on $|z|\ge\delta$ for every fixed $\delta>0$, with $a$ allowed to depend on $\delta$. On the full space take the minimum with $|d-z|$.
\end{maintheorem}

The supremum is outside the probability. Each deterministic sequence of shifts is allowed. At degree two a cycle with an even number of row vertices gives a zero singular value at the origin. We give the fixed-degree argument on the full space for more general deterministic perturbations.

\begin{maintheorem}\label{p42:sparse}
Fix integers $d\ge3$, $k\ge1$ and constants $M,\epsilon>0$. Let $Z$ have complex entries of modulus at most $M$ and at most $k$ nonzero entries in any row or column. Suppose
\begin{equation}\label{p42:test}
 \min\{\|(Z-dI)\one\|_2,\|(Z^t-dI)\one\|_2\}\ge\epsilon\sqrt N .
\end{equation}
Then for some finite $a=a(d,k,M,\epsilon)$,
\[
          \sup_Z\Prb\{\smin(A-Z)\le N^{-a}\}=o(1).
\]
\end{maintheorem}

In particular $Z$ can be a fixed polynomial in other permutation matrices independent of $A$, with value different from $d$ when all letters are set equal to one. Condition on the other matrices. More generally the conclusion holds for independent $Z$ satisfying the hypotheses with high probability.

He and Huang \cite[Theorem 1.3]{b43-hh} prove a vanishing lower-tail probability at $\exp(-cN)$ for fixed Gaussian rational shifts outside $\{0,d\}$ in their proof of the oriented Kesten--McKay law. Their switch compares adjacent samples. We use a second comparison on four pairs of slots and bound the mutual information between the two responses. This gives the polynomial scale without an arithmetic restriction on the shift. For previous polynomial estimates in growing degree see Litvak, Lytova, Tikhomirov, Tomczak-Jaegermann and Youssef \cite{b42-lit}. Our estimates concern fixed degree and give no specified rate in the probability.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[thick,>=Stealth,font=\small]
\foreach \j/\y in {1/2.1,2/1.05,3/0}{
\node[draw=MidnightBlue,fill=MidnightBlue!5,minimum width=2.5cm,minimum height=7mm] (a\j) at (0,\y) {$x,\ v_{\j}$};
\node[draw=teal,fill=teal!6,minimum width=2.5cm,minimum height=7mm] (b\j) at (8,\y) {$w_{\j},\ y$};
}
\draw[->] (a1)--(b3);\draw[->] (a2)--(b1);\draw[->] (a3)--(b2);
\draw[BrickRed] (-1.32,-.41) rectangle (1.32,.41);
\draw[BrickRed] (6.68,-.41) rectangle (9.32,.41);
\node[below] at (0,-.50) {$\sum v_j=(Z^t y)_i$};
\node[below] at (8,-.50) {$\sum w_j=(Zx)_i$};
\node[above] at (4,2.45) {A uniform bijection matches pairs};
\end{tikzpicture}
\caption{At each vertex one slot can be recovered on each side once all vertex values are known. The arrows illustrate the matching of slot types across the graph. In degree three the two savings already bound the mutual information of a matched pair independently of resolution.}\label{p42:paired}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
All complex shifts&Theorem~\go{regular} separates the constant mode.\\
Sparse perturbations&Theorem~\go{sparse} uses the inverse response to a switch.\\
Individual equations&Lemmas~\go{growthreg} and \go{diffuse} exclude atoms even for sparse forcing.\\
Permutation polynomials&Theorem~\go{many} allows repeated generators of unrestricted rank.\\
Two equations&Lemma~\go{mutual} bounds the information of the matched pair.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip

\section{Growth and matching}\label{p42:sec2}
Let $D$ sum the $d$ slots at each vertex and let $\Pi$ be the uniform permutation matrix on slots. Thus $A=D\Pi D^t$. Write $B=A-Z$. We work in the configuration model. Conditioning on a zero-one matrix, with the diagonal forbidden if required, gives the corresponding uniform law since there are $(d!)^{2N}$ bijections per matrix. For fixed $d$ the conditioning probabilities stay bounded below \cite[Lemma 2.2]{b43-hh}. Both statements follow for the two uniform laws by this transfer.

\begin{lemma}\label{p42:growthreg}
For $d\ge3$ prescribe a bounded number of exceptional vertices independently of the matching. With probability tending to one the following holds. For any vector $x$ write $U_r=\{i:|x_i|\ge r\}$. There are $L>1$, $\eta,\alpha>0$ depending only on the fixed bounds such that
\[
            |U_{r/L}|\ge(1+\eta)|U_r|
\]
if $1\le |U_r|\le\alpha N$ and $|(Bx)_i|\le r/4$ off the prescribed vertices.
\end{lemma}
\begin{proof}\pf{growthreg}
For a set of $m$ column vertices exclude the prescribed rows and all rows of $Z$ meeting the set. At most $km+O(1)$ rows are excluded. With high probability every such set with $m\le\alpha N$ meets at least $(d-1-1/4)m$ distinct other rows through the matching. Indeed for $l=\lfloor(d-1-1/4)m\rfloor$ the probability of a failure for size $m$ is at most
\[
       \binom Nm\binom Nl\left((km+O(1)+l)/N\right)^{dm}
                   \le \big(C(m/N)^{1/4}\big)^m .
\]
Sum for sufficiently small $\alpha$. At least $(d-2-1/2)m$ nonexcluded rows are then hit just once. For the set $U_r$, each such row requires a further input of modulus at least $r/L$ outside $U_r$, by the triangle inequality with $L>4(d+kM)$. Each further input serves at most $d+k$ rows.
\end{proof}

For a unit vector satisfying the hypothesis off the exceptions with residual at most $N^{-a_0}$, choose $0<\beta<1$ with $L^\beta<1+\eta$, and $a_0>2+1/\beta$. Maximize $r^\beta|U_r|$ at $r=l$. Then $l\ge N^{-1/2-1/\beta}$ from the largest coordinate. Consequently $|U_l|>\alpha N$ by the lemma. After division by $l$ the empirical tails are bounded by $R^{-\beta}$ for $R\ge1$, and mass at least $\alpha$ remains at modulus at least one. The residual away from exceptions tends to zero. The same proof works for the transpose.

\subsection*{Counting labels}
Use complex labels on the slots, possibly pairs. The two arrays are matched by $\Pi$, and we quantize by finite partitions, identical at the two ends. Let $p$ denote the common pooled law, using a uniform slot. For each fixed choice of finite records we use below, prescribe their empirical histograms and take the uniform law on the resulting class of pairs of arrays \emph{before} matching. Write $\HH$ for entropy in natural units. On events of probability tending to one, every realized class has
\begin{equation}\label{p42:count}
       \HH(\text{arrays})\ \ge\ dN\HH(p)-o(N).
\end{equation}
Indeed a prescribed pair of arrays matches with probability $\prod_j(dN p_j)!/(dN)!$. There are polynomially many histograms, so Stirling's formula and the union bound suffice. In counting we may impose equalities of repeated slot labels. Marks made from $Z$ and its support are deterministic. The records below involve only fixed finite alphabets and ordered lists of at most $k+d$ neighbouring values in each equation. We can impose \eqref{p42:count} simultaneously along a diagonal sequence for all fixed alphabet sizes and finite record schemes used below. This includes arbitrary label partitions, since the count is on the resulting finite arrays. For coefficient marks we need only fixed finite grids of the bounded coefficients converging to exact values. All bounds hold along any deterministic sequence of matrices $Z$.

We use two consequences of this counting rule. In limits take subsequences of empirical laws at a uniform vertex, keeping the bounded coefficient lists and their lengths, all the slot labels and the values at the neighbours in each indicated row of $Z$ or $Z^t$. Pad shorter lists with unused positions and always use distinct neighbours. The tail bounds ensure tightness by bounded incidence. For a grid of mesh $\rho$ choose a translate with null boundaries in the limiting marginals. We can use nested grids of this kind. All grid entropies are finite by the tail bound. Inequalities for finite partitions pass first to the limit at fixed finite resolution, then to full grids by increasing finite truncations. For conditional entropy of one grid variable given a finite list this follows by writing it as a difference of joint entropies. The coefficient records may subsequently be refined to their full values by conditional entropy convergence. These passages apply also when the limit was selected from the realized arrays, since \eqref{p42:count} holds simultaneously for all their finite records.
\section{A single response}\label{p42:sec3}
\begin{lemma}\label{p42:diffuse}
Under the hypotheses of Theorem~\ref{p42:sparse}, with probability tending to one, all unit vectors with $\|Bx\|_\infty\le N^{-a_0}$ off the prescribed vertices satisfy
\[
    \sup_{z\in\C}N^{-1}\#\{i:|x_i-z|\le N^{-a_0}\}=o(1).
\]
The statement also holds for $B^t$.
\end{lemma}
\begin{proof}\pf{diffuse}
Use the normalization following Lemma~\ref{p42:growthreg}. At a uniform row write $w_1,\ldots,w_d$ for the slots of $\Pi D^t x$ and $x_1,\ldots,x_h$ for the vertex values at the distinct neighbours in the row of $Z$, with nonzero coefficients $z_j$. The mark $m$ consists of $h$ and the coefficients in increasing column order. Some coefficients may tend to zero. The pooled law of the slots equals the uniform vertex law of $x$. Denote its limit by $\mu$. In any limit
\begin{equation}\label{p42:sumreg}
                         \sum_{j=1}^d w_j=\sum_{j=1}^h z_j x_j
\end{equation}
almost surely, since a bounded set of exceptions has vanishing frequency.

Fix one slot index $b$ to omit. We claim that the joint law of the mark and the list
\[
                 T=(x_1,\ldots,x_h,(w_j)_{j\ne b})
\]
is absolutely continuous with respect to the law obtained by keeping the mark and drawing the indicated $h+d-1$ entries independently from $\mu$. If $\mu$ is purely atomic these laws agree.

To prove the claim, store the vertex array $x$ and the $d-1$ retained output slots in every row. For a finite partition of the labels this gives $dN$ stored symbols. Compare their uniform-class distribution from \eqref{p42:count} with the product law $p^{\otimes dN}$, using relative entropy $\KL$. Record the joint row histogram of $(m,T,w_b)$ with finite marks. Let $h_b$ denote the conditional entropy of $w_b$ given the recorded $m,T$ in this histogram. The full array has entropy at most the entropy of the stored symbols plus $Nh_b$ by conditioning and concavity. Use the product cross entropy for the stored symbols. With $p_b$ the empirical marginal of $w_b$ this gives
\[
 N^{-1}\KL(\text{stored law}\,\Vert\,p^{\otimes dN})
 \ \le\ h_b+\HH(p)-\sum_v p_b(v)\log(1/p(v))+o(1).
\]
Indeed the full two arrays have total counts $2dNp$, while one stores one copy of each repeated input and omits the slot with counts $Np_b$. The last two terms before the error cancel on averaging over $b$. Each relative entropy is nonnegative. Thus for each omission it is bounded after division by $N$ by $\sum_b h_b+o(1)$.

The sum of the relative entropies for the individual row lists from the corresponding product laws is at most $\max(k,1)$ times the full relative entropy of the stored symbols. To see this order the stored symbols and expand by the chain rule. Each conditional divergence can only increase in expectation on conditioning on all earlier symbols, and each symbol occurs in at most $\max(k,1)$ lists. Average over rows and use convexity within each mark. We obtain the same bound with this factor for the divergence of the recorded law of $(m,T)$ from the product prescription in the claim.

Pass to nested grids as above. At fixed mesh $\rho$, \eqref{p42:sumreg} puts the missing label in a disk of radius $C\rho$ given the true mark and the retained cells. Each $h_b$ is therefore bounded independently of mesh in the limit. Monotone convergence of relative entropy under refinement proves absolute continuity. For a purely atomic pooled law, restrict the missing value to a finite set of mass at least $1-\delta$ in its marginal. At small mesh at most one of those values is possible. The entropy bound becomes the binary entropy of $\delta$ plus $O(\delta)$, for $0<\delta<1/2$. Letting $\delta$ decrease proves equality of the laws.

Let $p_0$ be the total mass of the atoms of $\mu$. If $w_b$ takes an atomic value of $\mu$, so must all the other slots, by \eqref{p42:sumreg} and the claim. Indeed under the product prescription we may fix everything except one other slot and test a countable set. This works for every omission. All $d$ indicators coincide. Use their binary partition in \eqref{p42:count}, passing by approximation in the pooled law if necessary. The input array uses one symbol per vertex, and the output indicators also agree at each limiting vertex. Subadditivity gives $dH_2(p_0)\le2H_2(p_0)$, where $H_2$ is binary entropy. Hence $p_0$ is zero or one.

In the second case the equality part of the claim gives law $\mu$ to every slot by omitting a different slot. The sum in \eqref{p42:sumreg} expresses $w_b$ as a variable independent of the other $d-1$ slots minus their sum. Thus its law is a convolution involving at least two independent copies of the negative of $\mu$. If $\phi$ is the characteristic function of $\mu$ on $\R^2$, then $|\phi|\le|\phi|^{d-1}$. Continuity at zero makes $\mu$ a point mass, say at $c$. By the normalization $c\ne0$. Now \eqref{p42:sumreg} forces $\sum z_j=d$ almost surely, contrary to \eqref{p42:test} and boundedness of the marks.

Thus every limit is atomless. Any failure of the disk estimate would give an atom, by tightness and the polynomial lower bound on the normalizing scale. The transpose uses the second test in \eqref{p42:test}.
\end{proof}

\section{Two equations on one matching}\label{p42:sec4}
Take $Bx=f$, $B^t y=g$ with bounded numbers of exceptional vertices. Suppose the right sides tend to zero uniformly elsewhere, and the two empirical vertex laws have tails bounded by $C R^{-\beta}$ for $R\ge1$. On the column and row slots put respectively
\[
      (D^t x,v),\quad(w,D^t y),\qquad
      v=\Pi^tD^t y,\quad w=\Pi D^t x .
\]
They are matched pairs. Denote the limiting pooled law of a pair by $\nu$, with marginals $\nu_x,\nu_y$.

\begin{lemma}\label{p42:mutual}
On the events of \eqref{p42:count} every such limit satisfies
\[
      (d-2)\KL(\nu\,\Vert\,\nu_x\otimes\nu_y)\le C(d,k,M).
\]
In particular if either marginal is atomless then the sum of the two coordinates is atomless.
\end{lemma}
\begin{proof}\pf{mutual}
Use common grids for each occurrence of a given scalar label. Write $H,H_x,H_y$ for the pooled pair entropy and the two marginal entropies at that resolution. Store $x,y$ first. For each side omit one slot per vertex. The remaining $v$ labels are encoded conditionally on $x$ at their vertex, and the $w$ labels conditionally on $y$. Average over the choice of omitted index on each side. The mean conditional entropy of a retained slot is at most the pooled conditional entropy by concavity. Each of the two missing slots costs bounded entropy in the limit. Indeed the sums are prescribed by $Z^t y$ and $Zx$ and the row records may keep all the required vertex cells and coefficients. The finite record and refinement argument of Section~II.2 therefore gives
\[
          d H\le H_x+H_y+(d-1)(H-H_x+H-H_y)+C .
\]
Rearrange and refine the grids. Absolute continuity with respect to the independent product excludes an atom of the sum.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{p42:sparse}]\pf{sparse}
Let $a=e_i-e_j$ for two uniformly chosen distinct row slots. Put $b=\Pi^t a$. Exchanging the matches gives $B'=B-Da b^t D^t$. If $r$ is a least right singular vector of $B$ and $l$ a least left singular vector of $B'$, both of unit norm, then
\[
         |l^*Da|\,|b^t D^t r|\le \smin(B)+\smin(B').
\]
Use fixed rules for ties. Conditional on the original matching the column pair is uniform, and conditional on the switched matching the row pair is uniform. Apply Lemma~\ref{p42:diffuse} to $r$ and to $\bar l$ in the switched system. Thus for $a_1>2a_0+2$ the two minima are both below $N^{-a_1}$ with probability $o(1)$.

On invertibility write $G=B^{-1}$, $H=\Pi D^t G D$. We show that for some $a_2$ the event
\begin{equation}\label{p42:badreg}
              |1-a^t H a|\le N^{-a_2}
\end{equation}
has probability $o(1)$ together with invertibility. First consider
\[
         (H+H^t)a=\Pi D^t x+D^t y,\qquad
         x=GDa,\quad y=G^t Db .
\]
The exceptional row vertices for $x$ are independent of the matching. The exceptional column vertices for $y$ are also independent of it since the image pair is uniform conditional on the matching. With probability $1-O(1/N)$ both differences after applying $D$ have norm $\sqrt2$. Thus both solution norms are bounded below by a positive constant by the norm bound on $B$.

Divide the solutions by the larger of their two maximizing scales from Section~II.2, computed before unit normalization. This scale is at least $cN^{-1/2-1/\beta}$. Both tail bounds hold, and at least one limit has positive mass away from zero. For such a marginal the proof of Lemma~\ref{p42:diffuse} gives atomlessness, since it used only the tail bound, the limiting row equation and positive mass away from zero. Lemma~\ref{p42:mutual} now gives an atomless limit of the normalized sum. In particular for $a_2>2+1/\beta$ a second uniform difference $a'$ satisfies
\[
                 |(a')^t(H+H^t)a|\le4N^{-a_2}
\]
with probability $o(1)$ on invertibility, in the sense of joint probability. The conclusion follows by the same tightness argument as for disks in Lemma~\ref{p42:diffuse}.

Let $M=dN$. Conditional on the matching put
\[
 h(i,j)=1-(e_i-e_j)^tH(e_i-e_j),\qquad
 W_{ij}=\mathbf1_{\{i\ne j,\ |h(i,j)|\le N^{-a_2}\}} .
\]
Set $W=0$ for singular $B$ and $p=M^{-2}\sum W_{ij}$. With independent uniform slots, two applications of Cauchy--Schwarz give
\[
 p^4\le \E_{i,i'}\big(\E_j W_{ij}W_{i'j}\big)^2
       =\E_{i,i',j,j'} W_{ij}W_{i'j}W_{ij'}W_{i'j'} .
\]
The alternating sum on a marked rectangle is
\[
 h(i,j)-h(i',j)-h(i,j')+h(i',j')
    =(e_i-e_{i'})^t(H+H^t)(e_j-e_{j'}).
\]
Its modulus is at most $4N^{-a_2}$. The preceding estimate applies to the two disjoint differences. Coincidences cost at most $6/M$, so $\E p\le(\E p^4)^{1/4}=o(1)$.

If $\smin(B)>N^{-a_1}$ and \eqref{p42:badreg} fails, the rank-one inverse formula yields
\[
             \|(B')^{-1}\|\le N^{a_1}+2 N^{2a_1+a_2}.
\]
Choose $A_*>2a_1+a_2+2$ and put $s=\smin(B)$, $s'=\smin(B')$. Exchange of a uniform pair preserves the law. Hence
\[
 \Prb(s\le N^{-A_*})=\Prb(s'\le N^{-A_*})
 \le\Prb\big(\max(s,s')\le N^{-a_1}\big)+\frac{M}{M-1}\E p=o(1).
\]
All constants were fixed before choosing the deterministic sequence $Z$. Taking a sequence within $1/N$ of the supremum proves uniformity.
\end{proof}

\section{The constant direction and degree two}\label{p42:sec5}
\begin{proof}[Proof of Theorem~\ref{p42:regular}]\pf{regular}
For $|z|>d+1$ the norm bound suffices. Near $d$ we use a uniform expansion estimate for every $d\ge2$. With high probability every set of $m\le N/2$ vertices has at least $\gamma dm$ outgoing edges leaving it, for some fixed $\gamma>0$. Indeed the failure probability at size $m$ is at most
\[
   \frac{\binom Nm}{\binom{dN}{dm}}
           \sum_{l\le\gamma dm}\binom{dm}l\binom{d(N-m)}l
     \le (dm+1)(m/N)^{(d-1)m}
                       (e^2 N/(\gamma^2 m))^{\gamma dm}.
\]
Use $\binom{dN}{dm}\ge\binom Nm^d$. Choose $\gamma$ small enough to absorb the constant using $m/N\le1/2$, leaving a positive power of $(m/N)^m$. These bounds sum to $o(1)$.

For a nonnegative function $h$ supported on at most half the vertices, integration of the cuts of $h^2$ yields
$\sum_{i,j} A_{ij}|h_i^2-h_j^2|\ge 2\gamma d\|h\|^2$ since the two directed cut sizes coincide. Cauchy--Schwarz gives $\sum A_{ij}|h_i-h_j|^2\ge\gamma^2 d\|h\|^2$. Apply this to both parts after subtracting a median of a real mean-zero function. Their squared differences sum to at most the squared difference of the function, and subtracting a median increases its squared norm weakly. Applying the result to real and imaginary parts gives
\[
       \operatorname{Re}\langle(dI-A)u,u\rangle
            \ge\tfrac12\gamma^2 d\|u\|^2\qquad(u\in E).
\]
This proves a constant bound for $|z-d|\le\gamma^2d/4$. For $d\ge3$ Theorem~\ref{p42:sparse} covers the remaining compact set.

For degree two a uniform configuration has the law
\[
               A=P(I+S)
\]
where $P$ is uniform, independent of $S$, and the weight of $S$ is proportional to $2^{-c(S)}$ with $c(S)$ the number of cycles. Indeed a bipartite degree two matrix is a union of even cycles, including double edges. Each ordinary component has two ordered decompositions into matchings, and a double edge has one. Each component contributes one cycle to $S$. The resulting weight is $2^{-b}$ for $b$ double edges, precisely the slot multiplicity weight after removing the common factorials. This also verifies the model when conditioning on simplicity.

For every fixed $l$, the number of sites in cycles of length at most $l$ is tight under this law. The total weight at size $n$ is $W_n=\prod_{j=0}^{n-1}(j+1/2)$ by insertion of the last element. The expected number of cycles of fixed length $j$ is $(N)_j W_{N-j}/(2jW_N)$ with falling factorial, bounded as $N$ grows.

Multiply $A-zI$ on the left by $-P^t/z$. The resulting matrix is $P^t-(I+S)/z$. Apply the fixed-parameter argument of Theorem~\ref{p43:fixed}. We detail the uniformity needed here. Conditional on $S$, counting sparse endpoints uses only bounded degree on its cycles and tightness of the short sites. For clarity let $C_j$ be the number of $j$-cycles of $S$. For each fixed $L$,
\[
 \E\sum_{j\le L}j C_j
 =\frac12\sum_{j\le L}\frac{(N)_j W_{N-j}}{W_N}=O_L(1).
\]
Thus the exceptional count is tight and its density vanishes in probability. For any finite collection of radii we may first cap these counts with arbitrarily small probability loss. Conditional on the cycles, $P$ is still uniform. For $K(w)=(1+w)/z$ all nonzero coefficients and every singular value of the independent local column pairs in that growth argument are bounded below on the compact shift set with $|z|\ge\delta$ away from two. Indeed the pairs are translates of singletons or translates of two consecutive equal entries, with only their scalar multipliers depending on $z$. Exponents may thus be chosen uniformly. Along any converging subsequence of shifts the limiting recurrence uses its limiting $z$. It has invertible constant mode since $z\ne2$, and the obstruction is impossible since $(1+w^{-1})(1+w)/z^2$ is nonconstant. The same atom and switching estimates apply along this subsequence. Compactness proves the required uniformity.
\end{proof}

\section{Polynomials with repeated permutations}\label{p42:sec6}

The entropy argument needs three independent matches per vertex. All other terms can be an arbitrary fixed polynomial in other independent permutations. We state the matrix version. Write $S=(S_1,\ldots,S_m)$ for independent uniform permutations and allow inverse letters as well as positive powers.

\begin{maintheorem}\label{p42:many}
Let $F$ be any fixed square matrix of order $b$ over $\C\mathbb F_m$, and let $P_{ij}$, $1\le i\le b$, $1\le j\le d$, be independent uniform permutation matrices, independent of $S$. Let $d\ge3$ and $c_{ij}\ne0$ be fixed complex numbers. Then
\[
        F(S)+\operatorname{diag}_{1\le i\le b}
                              \Big(\sum_{j=1}^d c_{ij}P_{ij}\Big)
\]
has empirical eigenvalue law converging weakly in probability to Brown measure at independent free Haar generators, with normalized matrix trace.
\end{maintheorem}
Thus, for example, the polynomial part can contain arbitrary words in two repeatedly occurring variables, including their commutator, with matrices of arbitrary rank. By a free basis change the displayed generators may be replaced by the members of any free basis. Indeed elementary Nielsen transformations preserve the uniform product law on a finite group.

\begin{proof}\pf{many}
Permute the block coordinates to put the support of $F$ in block triangular form. Both the characteristic polynomial and the free determinant factor over the diagonal blocks, the latter for almost every shift by affiliated triangular elimination as in Theorem~\ref{p43:feedback}. It suffices to work with a strongly connected diagonal block, allowing a singleton.

Fix a shift $z$ outside the finite spectrum of
$F(1)+\operatorname{diag}_i(\sum_j c_{ij})$. Condition on $S$. Put $Z=zI-F(S)$ and regard the $b$ coordinates as types of $N$ vertices each. Every row and column of $Z$ has uniformly bounded support and entries. Each off-diagonal edge of $F$ has a nonzero coefficient to a neighbour of the indicated type on a fraction tending to one of its rows and columns, in probability. In fact distinct reduced words in a fixed entry act differently except on a vanishing fraction of sites, by exposing their finite paths in the independent permutations. Work along any deterministic sequence with that property. The action of $Z$ on type constants is exactly $zI-F(1)$, and the transpose has the transposed action.

We give the modifications of Theorem~\ref{p42:sparse}. Use $d$ slots at every vertex, with matchings independent and uniform within each type and slot index, and multiply the $j$th term of each row sum and transpose sum in type $i$ by $c_{ij}$. In the expansion bound with $m'$ selected vertices, the probability that all their matches fall into prescribed rows of total size at most $C m'$ is at most $(C m'/N)^{dm'}$, by multiplication within the independent matchings. The binomial counts now use $bN$ vertices. The powers of $m'/N$ are unchanged. Singleton estimates use the minimum absolute coefficient. Normalize on all $bN$ vertices at once.

For a scalar equation let $p_i$ be the grid law in type $i$. Every output slot index in this type has the same law $p_i$. The counting lower bound is $dN\sum_i\HH(p_i)-o(N)$ by independent matching. Store the vertex labels and $d-1$ slots per vertex as in Lemma~\ref{p42:diffuse}, using their own type laws in the product reference, and include the neighbour types in the row marks. The stored product cross entropy is now exactly $dN\sum_i\HH(p_i)$. Thus the same argument gives absolute continuity of each row list relative to independent draws of the indicated types, and equality if all marginals are purely atomic. The missing slot is recovered with bounded cell error because its coefficient is nonzero.

In each type the $d$ atomic indicators coincide as before. The binary comparison is $d\sum_i H_2(p_{0,i})\le2\sum_i H_2(p_{0,i})$ for their probabilities $p_{0,i}$. A purely atomic type forces pure atomicity at every outgoing neighbour type. Indeed if that neighbour law were atomless, a nonzero coefficient in the omitted-slot equation would preclude an atom by the row-list absolute continuity. Connectivity therefore gives pure atomicity throughout or atomlessness throughout.

In the atomic case write $\phi_i(t)=\int\exp(\mathrm i\operatorname{Re}(t x))\,d\mu_i(x)$ for the characteristic function of the limiting vertex law of type $i$. Independence of the stored slots from the row marks and neighbours gives for every omission $l$
\[
              |\phi_i(c_{il}t)|\le\prod_{j\ne l}|\phi_i(c_{ij}t)|.
\]
Multiply over $l$. Near zero the product is positive, hence one since $d\ge3$. Each law is a point mass. The type-constant equation forces all these points to be zero by the choice of $z$, a contradiction for a normalized nonzero limit. The same reasoning applies to the transpose by reversed connectivity.

For the two equations retain unweighted slot labels, with the coefficients entering only in the recovery of the missing slots. Write $H_{ij}$ for the entropy of the matched pair in type $i$ and slot $j$, with marginal entropies $h_i,k_i$ independent of $j$. Each matching now pays its own pair entropy. Averaging the omission uniformly gives
\[
 \sum_{i,j}H_{ij}\le \sum_i(h_i+k_i)
          +\frac{d-1}{d}\sum_{i,j}(2H_{ij}-h_i-k_i)+C .
\]
Consequently $(d-2)\sum_{i,j}(h_i+k_i-H_{ij})\le dC$. This gives the required absolute continuity for each individual matching. Switch two images within any fixed matching. The update of the vertex matrix is $-c_{ij}Da b^t D^t$, using the unweighted slot sum $D$. In \eqref{p42:badreg} the test becomes $1-c_{ij}a^t H a$. Both $H$ and the two forced vectors use the unweighted $D$, so the double difference still tests the sum of the two labels, multiplied by $c_{ij}$. Both tested pairs are uniform in their type. All nonzero normalized limits were shown atomless in every type, and the proof of Theorem~\ref{p42:sparse} gives a polynomial lower bound at this $z$. The sequential argument and the high probability word separation give the same conclusion without conditioning.

For almost every $z$ the free shift has finite logarithmic integral \cite{b43-hs}, hence is injective. Its singular law satisfies a power bound at zero \cite[\S3]{b43-sau}. For the finite shift let $F_N(h)$ be the fraction of singular values at most $h$. Apply the comparison in Theorem~\ref{p43:log} to its Hermitian dilation. The word length is linear in test degree and the number of letters is fixed, so connected trace patterns have the same falling-factorial denominators. Put $h_0=N^{-1/32}$. For some $\gamma_z>0$,
\[
             \E F_N(h)\ll_z h^{\gamma_z}+h_0
                   \quad(h_0\le h\le1).
\]
Enlarge the least singular exponent $a$ to exceed $1/32$. By monotonicity, for $h_0<\eta<1$,
\[
 \E\int_{N^{-a}}^\eta F_N(h)\frac{dh}{h}
 \ll_{z,a}(h_0^{\gamma_z}+h_0)\log N+\eta^{\gamma_z}.
\]
The omitted integral is zero with probability tending to one. For fixed $\eta$, moment convergence handles the logarithm truncated at $\eta$. Markov's inequality and then $\eta\downarrow0$ give convergence in probability of the potentials. The eigenvalues stay in a fixed disk, so averaging translates of $\log|z|$ bounds their local $L^2$ norms. Apply the subsequence and Laplacian argument of Theorem~\ref{p43:feedback}.
\end{proof}

\begin{research}\label{question-1}
For fixed $d\ge3$, is there a constant $C_d$ such that for every $0<t<1$,
\[
    \limsup_{N\to\infty}\ \sup_{z\in\C}
       \Prb\{\smin((A-zI)|_E)\le t/N\}\le C_d t\ ?
\]
\end{research}

\begin{research}\label{question-2}
Under the assumptions of Theorem~\ref{p42:sparse}, suppose $(A,Z)$ has a limiting joint $*$-distribution in probability. Does the empirical eigenvalue law of $A-Z$ converge in probability to Brown measure of the limiting difference for every such deterministic sequence $Z$?
\end{research}
\par\endgroup

\begingroup
\piece{III}{Laurent coefficients and repeated paths}{46}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p46:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p46:#1}, \hyperref[p46:proof:#1]{proof on p.~\pageref*{p46:proof:#1}}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\U}{\mathbb T}
\newcommand{\D}{\Delta}
\newcommand{\law}{\operatorname{law}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\section{A repeated permutation}\label{p46:sec1}
Let $S,P_1,\ldots,P_d$ be independent uniform permutations of $N$ points. Write $Sx(v)=x(\sigma(v))$ and similarly for $P_i$ with permutations $\sigma_i$. Use $s,p_i$ for free Haar unitaries with their group trace. For an operator in matrices of order $b$ use $\tau_b$ for the trace with normalized matrix trace. Its Brown measure is the distributional Laplacian of $\tau_b\log|zI-A|$ divided by $2\pi$. Empirical eigenvalue laws count algebraic multiplicity with total mass one.

\begin{maintheorem}\label{p46:one}
For fixed $b,d$, let $D$ be any $b$ by $b$ complex Laurent polynomial matrix in one variable, $b_i$ Laurent columns and $c_i$ Laurent rows of length $b$. The empirical eigenvalue law of
\[
                      D(S)+\sum_{i=1}^d b_i(S)P_i c_i(S)
\]
converges weakly in probability to the Brown measure of $D(s)+\sum_i b_i(s)p_i c_i(s)$.
\end{maintheorem}

In particular this gives the unperturbed law for $P_1+f(S)$ with arbitrary Laurent polynomial $f$, and for pencils with one arbitrary variable coefficient and every other variable coefficient of rank at most one. In the next statement $\Pi=\operatorname{diag}(P_i)$.

\begin{maintheorem}\label{p46:words}
Let $D,V,W,C$ have Laurent polynomial entries of compatible sizes, with $D$ of order $b$ and $C$ strictly upper triangular of order $d$ after a fixed permutation of indices. Then
\begin{equation}\label{p46:model}
                    A_N=D(S)+V(S)(\Pi-C(S))^{-1}W(S)
\end{equation}
has empirical eigenvalue law converging weakly in probability to the Brown measure of the same expression at $s,p_1,\ldots,p_d$.
\end{maintheorem}

The inverse expands as a finite sum. Different monomials can therefore contain the same $P_i^{-1}$, but all paths pass through the same scalar coordinate for that letter. For example the products $P_1 S^2 P_3$ and $P_2 S^{-1} P_3$ may share the last factor. In contrast $S$ may occur on either side of any letter, with either sign and arbitrary matrix rank.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick,font=\small]
\foreach \i in {0,...,7}{
 \fill[MidnightBlue] (1.5*\i,1.6) circle (2pt);
 \fill[MidnightBlue] (1.5*\i,0) circle (2pt);
}
\foreach \i in {0,...,6}{
 \draw[->,MidnightBlue] (1.5*\i+.09,1.6)--(1.5*\i+1.4,1.6);
 \draw[->,MidnightBlue] (1.5*\i+.09,0)--(1.5*\i+1.4,0);
}
\draw[->,BrickRed] (3,1.48)--node[above right] {$p_j^{-1}$} (7.45,.09);
\draw[->,teal] (6,1.48)--(2.98,.09);
\draw[very thick,teal] (0,1.6)--(3,1.6);
\draw[very thick,teal,->] (7.5,0)--(5.98,0);
\node[above] at (1.5,1.7) {$\sigma^2$};
\node[below] at (6.75,-.07) {$\sigma^{-1}$};
\node[left] at (0,1.6) {$x$};
\node[right] at (10.5,0) {$y$};
\end{tikzpicture}
\caption{Two intervals in the cycles of the repeated permutation. Along an interval one reads a stationary limit of the coordinates. Between intervals the permutation of a different colour makes a fresh match. For a marked word we prescribe one such match after exposing its two ends. An additional word using the same match must follow a long prescribed segment or make two further contacts.}\label{p46:fig}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Eigenvalue law&Theorems~\go{one}, \go{words} and Corollary~\go{basis}.\\
The repeated letter&Lemma~\go{rates} and Proposition~\go{atomless} use the entropy of consecutive coordinates.\\
Second singular value&Proposition~\go{second} uses the growth estimate in Lemma~\go{growth}.\\
Paths with signed powers&Lemma~\go{hits} couples a growing family of indicators to independent Poisson counts.\\
Smallest singular value&Proposition~\go{switch} uses Lemma~\go{witness} on coefficients of bordered determinants.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip

Bordenave and Collins \cite{b43-bc} treat strong convergence of permutations off the constants. The logarithm at zero for a nonnormal polynomial needs further control. We use the switching and polynomial comparison ideas of He and Huang \cite{b43-hh} and integration of the logarithmic determinant in the shift variable. There the relation between incoming and outgoing variables is a fixed matrix at each site. Here it can involve the entire cycle through that site. We give the details for this case, including the dependence between paths with shared powers.

\section{A rational equation along the cycles}\label{p46:sec2}
Write
\[
              K(z,w)=C(w)+W(w)(zI-D(w))^{-1}V(w).
\]
Discard the compact set of $z$ for which $zI-D(w)$ is singular at some $w\in\U$. This set has area zero. It is semialgebraic of dimension at most one by the finite fibres over $w$. At every other shift, Schur elimination gives
\begin{equation}\label{p46:shift}
          |\det(zI-A_N)|=|\det(zI-D(S))|\ |\det(\Pi-K(z,S))|.
\end{equation}
The omitted denominator $\Pi-C(S)$ is triangular with unitary diagonal. The same log identity holds in the free algebra using ordinary matrix trace and the Fuglede--Kadison determinant, by multiplicativity and triangular elimination. Triangular changes with identity diagonal have determinant one by conjugation to changes tending to the identity.

Take the strongly connected components of the directed support of $K$ over $\C(z,w)$. All but finitely many shifts keep the support over $\C(w)$ and keep the classification of each nonzero entry as a single Laurent monomial or otherwise. This follows by comparing coefficients of the numerator and denominator, since possible monomial degrees are bounded. Also $I-K(z,1)$ is invertible off a finite set, by its value at infinity. Both determinants for $\Pi-K$ factor over diagonal components whenever those components are invertible in the respective settings. For the free logarithm one can use triangular multiplicativity for injective determinant-class diagonal blocks \cite[Theorem 3.14]{b46-luck}.

In this section and the next two fix a remaining shift and one component, renumbered with $d$ colours. Write $K=K(z,\cdot)$, $B=\Pi-K(S)$. A single vertex without a loop contributes nothing to the logarithm. A cycle with a single monomial on each edge will be treated separately. Thus we assume throughout these sections that the component is strongly connected and some column has two nonzero entries or an entry which is not a monomial. The same holds with rows in place of columns. We refer to this condition as branching, counting different powers in a single entry separately.

For a vector $X$ put $Y_i(v)=X_i(\sigma_i(v))$. If $BX=F$, then
\begin{equation}\label{p46:eq}
  Y=K(S)X+F,\qquad Q(S)Y=L(S)X+Q(S)F ,
\end{equation}
where $Q$ is a nonzero scalar Laurent polynomial, $L=QK$ is Laurent polynomial and $Q$ has no zero on the circle. Use $Q$ as a common denominator after cancellation. In particular $K$ has an absolutely convergent Laurent series with exponentially decaying coefficients.

\begin{lemma}\label{p46:growth}
There are $\delta,\eta,c>0$ and $A>1$ such that with probability tending to one, simultaneously for every $u>0$ and every solution of \eqref{p46:eq} with $\|F\|_\infty\le cu$,
\[
               |E_{u/A}|\ge(1+\eta)|E_u|,
       \qquad E_u=\{(i,v): |X_i(v)|\ge u\},\quad 1\le |E_u|\le\delta N .
\]
\end{lemma}
\begin{proof}\pf{growth}
Call one entry of $X$ and its matched entry of $Y$ the two ends of an arrow. Mark the $k=|E_u|$ arrows. Group their $2k$ ends into components by proximity on the cycles of $\sigma$, joining ends within $2M+2$ steps where all exponents of $Q,L$ have modulus at most $M$. Exclude from the count of components those touching cycles of length at most $10M+10$.

For every fixed $\epsilon>0$ and sufficiently small $\delta$, with probability tending to one at least $(1-\epsilon)k$ counted components occur for every such set of arrows. Conditional on $\sigma$, suppose at most $J$ sites lie on short cycles. For $v$ counted components choose their first ends in at most $\binom{2dN}{v}$ ways, using a fixed ordering. Connected subsets of size $j$ through an end number at most $C^j$, by a doubled spanning tree walk in a graph of bounded degree. The sizes and the short-cycle choices together cost at most $C^{2k}2^{2dJ}$. For any two endpoint sets of compatible colour sizes $k_i$, the matching probability is $\prod_i\binom N{k_i}^{-1}\le(k/N)^k$. Summing over $v\le(1-\epsilon)k$ gives at most $2^{2dJ}(C'(k/N)^\epsilon)^k$ for each $k$. These bounds sum to $o(1)$ for fixed $J$ by taking $\delta$ small. The expected number of sites on short cycles is bounded, so let $J$ increase after taking the limit.

Suppose $|E_{u/A}\setminus E_u|<\eta k$. Call a component exceptional if an end of a newly admitted arrow is within $2M+2$ steps. There are at most $C\eta k$ exceptional components. Away from these and from short cycles a singleton is impossible. Indeed the contribution of one end to $QY-LX$ is a translate of a nonzero polynomial column, and the other terms on its support have size $O(u/A+cu)$. In a two-end component the two translated columns must be proportional, since any independent pair has a bounded left inverse from a fixed finite list. Take $A$ large and $c$ small. Two $Y$ ends are impossible, since translates of the same nonzero finite sequence at different sites are independent on these short intervals, and different output colours have disjoint coordinates. One $X$ end of colour $j$ and one $Y$ end of colour $i$ require the entire column $K_{\cdot j}$ to be a scalar monomial times the $i$th coordinate vector.

The count of components and the budget of $2k$ ends now put all but $O((\epsilon+\eta)k)$ ends in nonexceptional pairs on long cycles. Indeed singletons cost at most $C\eta k$ among counted components, and each excess over two pays for a larger component or for ends on short cycles. Since each arrow has one end of each kind, pairs of two $X$ ends also account for only $O((\epsilon+\eta)k)$ ends. If the assertion failed for arbitrarily small $\epsilon,\eta$, a limit of normalized colour counts would be a probability supported on single-monomial columns and invariant under their deterministic transitions $j\mapsto i$. This would give a closed cycle of such columns, contrary to strong connectivity and branching. Choose fixed sufficiently small parameters.
\end{proof}
\section{Atomic values and entropy rate}\label{p46:sec3}
Use $H$ for Shannon entropy. Read the values at $\sigma^k(v)$ from a uniform site $v$. Subsequential process limits of these empirical laws are stationary. We write $h(Z)=\lim_l H(Z(1),\ldots,Z(l))/l$ for entropy rate with a finite or countable alphabet of finite one-site entropy.

\begin{lemma}\label{p46:rates}
On events of probability tending to one the following holds for every sequence of labellings and every subsequential stationary limit $(X,Y)$. For any finite Borel quantization of the individual colours, the same for input and output in each colour, the quantized process satisfies
\[
                   h(X,Y)\ge\sum_i H(X_i(0)).
\]
This also holds for countable quantizations of finite entropy.
\end{lemma}
\begin{proof}\pf{rates}
Fix a finite alphabet and a length $l$. For a prescribed empirical law $\lambda$ of the length $l$ windows of the pairs, the number of arrays is at most $\exp(N H(\lambda)/l+o(N))$. To see this take the uniform law on all arrays of that type. On cycles of length at least $l$ each site belongs to $l$ windows. The chain rule and reduction of entropy under conditioning bound the total entropy there by the sum of the window entropies divided by $l$. Add the short sites separately at cost $o(N)$, since their number is $o(N)$ with high probability. Concavity bounds the sum over all windows by $NH(\lambda)$. Conditional on $\sigma$, compatibility with the independent permutations costs $\prod_i M(\mu_i)^{-1}$, where $\mu_i$ are the common one-site marginals and $M(\mu)=N!/\prod_a(N\mu(a))!$. Unequal marginals are impossible. Stirling's formula and the polynomial number of types give the inequality for $H(\lambda)/l$ up to $o(1)$ simultaneously over arrays. A diagonal choice handles every fixed length and alphabet. Pass to the limit for continuity sets first, then approximate finite Borel partitions in the one-site laws. Coarsen countable partitions to finite ones and use monotonicity to finish.
\end{proof}

\begin{proposition}\label{p46:atomless}
There exists $a_0>0$ such that with probability tending to one all unit vectors with $\|BX\|\le N^{-a_0}$ satisfy
\[
             \max_i\sup_w N^{-1}\#\{v:|X_i(v)-w|\le N^{-a_0}\}=o(1).
\]
The assertion holds also for the adjoint.
\end{proposition}
\begin{proof}\pf{atomless}
Suppose otherwise along a sequence on the preceding events. Choose $0<\beta<1$ with $A^\beta<1+\eta$ and maximize $u^\beta|E_u|$ at $u=l$. Since the largest coordinate is at least $(dN)^{-1/2}$, $l\ge(dN)^{-1/2-1/\beta}$. Take $a_0>2+1/\beta$. Lemma~\ref{p46:growth} gives $|E_l|>\delta N$. Divide the coordinates by $l$. Each marginal tail above $R\ge1$ is bounded by $dR^{-\beta}$. Extract a stationary limit. It has some mass on $|X_i|\ge1$ for at least one colour, and some input marginal has an atom by the offending disks and tightness. The output and input marginals agree for each colour. Writing $Z$ for forward shift on sequences, in the limit
\begin{equation}\label{p46:filter}
                       Y=K(Z)X
\end{equation}
almost surely. Indeed the finite polynomial relation passes to the limit, and exponentially decaying Laurent series act absolutely almost surely by the uniform moment bound of every order $0<\gamma<\beta$. The series for $1/Q$ inverts that relation.

\paragraph{Finite windows.}
Every finite collection of distinct input coordinates in this process has law absolutely continuous with respect to the product of its marginals. To prove this quantize real and imaginary parts by a square grid of mesh $\rho$, using the integer cell indices. The quantized one-site entropies are finite by the moment bound. Denote quantizations by subscripts. We have
\begin{equation}\label{p46:rate}
           \sum_i H(X_{i,\rho}(0))-h(X_\rho)
                   \le h(X_\rho,Y_\rho)-h(X_\rho)\le C_K .
\end{equation}
For the last inequality the entire quantized input determines every output up to a bounded number of cells by absolute summability of the filter. More explicitly the rate difference is at most
$H(Y_\rho(0)\mid X_\rho(-m),\ldots,X_\rho(m))$
for each $m$, by the chain rule on a long interval with its two ends omitted. Let $m\to\infty$ using finite entropy. On $l$ consecutive sites the relative entropy of the quantized input law from the product is at most $l C_K$, since block entropy dominates $l$ times the entropy rate. Refining dyadic grids proves absolute continuity, for instance by the binary relative entropy bound on approximating sets.

\paragraph{What an atom forces.}
Let $E_i\subset\Z$ be the random set of positions at which $Y_i$ takes a value in its countable set of atoms. Let $G_j$ be the analogous set for $X_j$. For each nonzero entry $K_{ij}$ let $m_{ij}$ be its order at zero as a rational function. We claim
\begin{equation}\label{p46:include}
                      E_i+m_{ij}\subset G_j\quad\text{almost surely}.
\end{equation}
Here the expansion at zero is formal and may differ from the Laurent series on the unit circle.

For any finite set of positions $E$, the space of polynomials $p(w)$ supported on $E$ for which $pK_{i\cdot}$ is a Laurent polynomial row has codimension at most a fixed $D_0$. Indeed impose divisibility by a common denominator after removing its monomial factor, in the Laurent ring. Elimination in increasing order gives polynomials of distinct initial degrees covering all but $D_0$ elements of $E$. Choose these in advance for every finite set. When $E\subset E_i$, each $p(Z)Y_i(0)$ is in a fixed countable set. It equals a finite linear combination of inputs by \eqref{p46:filter}. Every input appearing with nonzero coefficient must then be atomic on this event. Under the product law this follows by fixing all other inputs, and absolute continuity applies. There are only countably many tests. At every initial degree $k$ the coefficient at $k+m_{ij}$ in $pK_{ij}$ is nonzero. Take $E=E_i\cap[1,l]$. The expected number of exceptions to \eqref{p46:include} in this interval is at most $D_0$ for every $l$. Stationarity proves the claim.

Consequently the atomic probabilities are ordered along every nonzero entry. By strong connectivity and equality of input and output marginals all coincide, and the inclusions are equalities. The common probability is positive. Apply Lemma~\ref{p46:rates} to the binary atom indicators. Each output indicator is a shift of an input indicator, so the joint rate equals the input rate. The input indicators are therefore independent over all sites and colours, since every block has maximal possible entropy.

If a row has two different inputs, their shifted indicators coincide, forcing the common probability to be one. Otherwise branching supplies a nonmonomial entry $K_{ij}$. Write its two lowest formal powers as $m,m+q$, $q>0$. For every initial position $k$ used in the elimination above with $k+q\notin E_i$, the coefficient at $k+m+q$ of $pK_{ij}$ is nonzero. Indeed the coefficient of $p$ at $k+q$ vanishes. This forces $k+m+q\in G_j$, contradicting the equality in \eqref{p46:include}. Again there are at most $D_0$ exceptional pivots in any interval. Stationarity gives $\Prb(0\in E_i,q\notin E_i)=0$, which forces probability one by independence.

\paragraph{Purely atomic laws.}
The right side of \eqref{p46:rate} can now be replaced by $o(1)$ as $\rho\downarrow0$. To see this, condition on the entire quantized input. The possible output values lie in a disk of radius $C\rho$. Choose a finite set of output tuples of probability $1-\epsilon$ or more. For small mesh at most one of these tuples lies in that disk. Conditioning on membership costs at most binary entropy $h_2(\epsilon)$ for $\epsilon<1/2$, and the complement costs at most $C'\epsilon$. Thus finite input blocks have relative entropy from their products tending to zero. The unquantized input coordinates are independent.

The largest point probability cannot increase on adding independent summands. All marginals therefore have the same positive maximum, by \eqref{p46:filter} and connectivity. In a sum with two nonzero contributions, equality forces a finite support for each of those summands. Indeed condition on all but one. At a maximizing atom the other summands must add to a translate of its finite maximizing set, and independence forces each to have finite support. Moreover if two independent discrete variables with common maximal mass $p$ have a sum with maximal mass $p$, each support fits into a translate of the other's maximizing set. Both are uniform on $1/p$ points. Any remaining independent tail must preserve the same maximum.

For clarity, if $p<1$ no row can have infinitely many nonzero contributions. For three independent nonconstant coordinates in the row, each has maximum $p$. Their first pair must have maximum $p$ and so must its sum with the third. The support of the pair would then have size $1/p$, although the sum of two finite supports of size $1/p$ in $\C$ has at least $2/p-1$ elements by projection to a generic real line. Thus all sums are finite. A branching row has finite support, and finiteness propagates to all inputs by connectivity. Support sizes cannot decrease along any edge and strictly increase at a branching row. This contradiction gives $p=1$. The resulting constant vector is fixed by $K(z,1)$, hence zero, contrary to the mass away from zero. The adjoint uses the reflected adjoint Laurent coefficients and inverse permutations with the same hypotheses.
\end{proof}

\section{A single possible small direction}\label{p46:sec4}
Switch the images of two distinct uniform sites $v,w$ in one colour $i$. With $a=e_{v,i}-e_{w,i}$ and $b=e_{\sigma_i(v),i}-e_{\sigma_i(w),i}$ this gives $B'=B-ab^t$. Use increasing singular values $s_j$.
\begin{proposition}\label{p46:second}
For every fixed shift as above, for some finite $a_1$,
\[
     \Prb(s_1(B)\le N^{-a_1},\ s_1(B')\le N^{-a_1})=o(1),
        \qquad \Prb(s_2(B)\le N^{-a_1})=o(1).
\]
\end{proposition}
\begin{proof}\pf{second}
Use a least right singular vector $v_0$ before the switch and a least left singular vector $w_0$ after it, with measurable tie rules. Then
\[
                 |w_0^*a|\,|b^t v_0|\le s_1(B)+s_1(B').
\]
At $a_1>2a_0+2$ one difference must be at most $N^{-a_0}$ on the joint event. For the right vector condition on the original permutations. For the left one condition on the switched permutations. Each pair of sites being tested is conditionally uniform in the respective experiment. Apply Proposition~\ref{p46:atomless}. Since $s_1(B')\le s_2(B)$, the second assertion follows.
\end{proof}
\section{A growing family of marked paths}\label{p46:sec5}
Put $t=1/z$ and retain a branching component. Expand at $t=0$,
\[
               K_{jk}(1/t,w)=\sum_{h\in\Z} k_{jkh}(t)w^h .
\]
Every coefficient of a fixed power of $t$ is a Laurent polynomial in $w$ by the geometric expansion of $(I-tD)^{-1}$. Draw a transition $j\to k$ for each nonzero series $k_{jkh}$. Its cost $r$ is its order at zero. Its site word is $\sigma^h$ followed by $\sigma_k^{-1}$. Thus a string of transitions has a freely reduced word in the permutations with powers of either sign for $\sigma$, and with only inverse occurrences of the other letters. For a given initial colour these words determine the strings uniquely. There are $O(r+1)$ possible transitions at cost $r$ and each has $|h|\le C(r+1)$. Zero cost transitions form an acyclic graph by the hypothesis on $C$. In particular a string of cost $m$ has ordinary word length $O(m+1)$.

Let $H(s)_{jk}=\sum_h s^{r_{jkh}}$, summing over the nonzero series. There is a unique $\alpha>1$ such that $H(\alpha^{-1})$ has spectral radius one. Indeed the radius at zero is zero and near one a finite strongly connected branching subgraph already gives radius greater than one. Strict increase follows from irreducibility and the presence of a positive cost. The number of strings of cost at most $m$ is $O(\alpha^m)$. Use a positive right eigenvector $v$ at $\alpha^{-1}$ to give each transition probability $\alpha^{-r}v_k/v_j$. A path can visit any cost level at most $d$ times. Summing these probabilities proves the bound. It holds also for reversed strings.

For any $\alpha_0<\alpha$ sufficiently close to $\alpha$, a finite collection of transitions can be chosen with rate $\alpha'>\alpha_0$ in place of $\alpha$, by continuity at $\alpha_0^{-1}$. For each fixed colour $i$ this finite graph has at least $c_0(\alpha')^m$ returns to $i$ at some cost in $[m,m+c_1]$ for all large $m$. In the associated finite Markov chain stop at the first crossing of level $m$. Its cost differs from $m$ by a bounded amount. Append a fixed bounded return path from its final colour to $i$. Distinct stopped strings remain distinct by the first crossing rule. Pigeonholing the bounded set of costs proves the assertion.

\begin{lemma}\label{p46:hits}
Fix finitely many distinct marked sites and a colour $i$. Put $m=\log_\alpha N$. For all strings from $i$ to $i$ of positive length and cost at most $1.02m$, and all ordered pairs of different marks, record the indicators of arrival from the first mark at the second. Their joint law differs in total variation by $o(1)$ from independent Poisson variables of means $1/N$.
\end{lemma}
\begin{proof}\pf{hits}
Write $L=O(\log N)$ for the largest word length. A path which repeats a site has probability $O(L^2/N)$, by exposure of a reduced word up to its first repeat. By symmetry fixing its start, the intersection with arrival at a given different mark has probability $O(L^2/N^2)$. For simple arrivals the internal sites are uniform without replacement. We may therefore require every recorded success to be simple and avoid other marks internally, at total cost $O(N^{1.02}L^2/N^2)$. Each remaining indicator has probability $1/N+O(L^2/N^2)$.

Discard costs below $.90m$ and strings with any transition cost above $.08m$. There are $o(N)$ of them. For a large transition of cost $r$ multiply the counts of prefixes and suffixes with total cost at most $1.02m-r$ and sum over costs and transitions. The bound is $O((1+m)^4\alpha^{.94m})$. For each retained word select the first transition crossing cost $.45m$, and designate its last letter $\sigma_k^{-1}$ as the middle edge. Its prefix through this edge costs at least $.45m$ and at most $.53m$. Its suffix strictly after this edge costs at least $.37m$.

For a retained indicator $I_\gamma$ condition on its being one as follows. Starting with unconditioned permutations, expose its prefix up to the input of the middle edge, and its suffix backwards up to the output. If these two paths are disjoint, simple and avoid the other marks, the required input and output slots are free, by reduction. Force the required match by swapping images. Conditional on the exposed paths, this makes the remaining bijection uniform subject to that match. The probability of the match before forcing depends only on the word, since the number of exposed slots of its colour is fixed. Thus conditioning the first exposure on success of the disjointness test gives precisely the required conditional law after forcing. On failure of this test, of probability $O(L^2/N)$, resample the conditional configuration separately. Write $J_{\xi\gamma}$ for the resulting indicators.

We give the details of the dependence estimate. For a fixed $\gamma$, at most $O((1+m)^3N^{.65})$ other words with marks can follow the exposed prefix through the middle edge from the same start, or follow the entire suffix including that edge to the same end. For a common prefix the remaining cost is at most $.57m$. For a common suffix the cost after the edge is prescribed by the letters, since the middle letter fixes its colour. The cost available before and including the middle transition is at most $.65m$. The powers before this letter can vary, accounting for a polynomial factor. We call these the common segments in the following count.

Before forcing, a successful path can be lost only if it uses the old match at the designated input or the old match at the designated output. For a given other success first expose its whole simple path. The prefix of $\gamma$ can then reach an input on this path by following it from its start, or by an unintended contact, of probability $O(L^2/N)$. The same alternatives hold for the reversed suffix. Following the path to use the relevant match requires one of the common segments. Indeed from a marked endpoint a simple walk on that path has only one direction, and a middle letter cannot be used backwards since all such letters have the same sign. If the walk leaves the path, re-entry requires a fresh contact. This gives a total expected loss on the good exposure bounded by
\[
             O((1+m)^3N^{.65}/N+N^{1.02}L^2/N^2).
\]

After forcing, condition on the simple marked path of $\gamma$. The second changed match, when present, is uniform among the remaining matches of its colour conditional on the resulting permutations, by the inverse swap. This costs at most $O(L/N)$ per successful path in conditional expectation. For the prescribed middle match, consider another simple success traversing it. A walk entirely on the prescribed path would have to be the same marked word. A walk which leaves it must return to it or reach another mark. Count a fresh arrival at the prescribed path or a mark as a contact. With just one contact the new walk consists of an initial part on the path, a single outside segment and a terminal part on the path, allowing empty parts. The common middle match therefore forces one of the common segments. This reasoning includes a direct new edge between two path sites. With two or more contacts a union bound over exposures costs $O(L^4/N^2)$ per word. Indeed all new matches are uniform among at least $N-2L$ slots, and a simple walk cannot reuse a newly exposed edge. For any distinct success at least one contact is necessary, costing $O(L^2/N)$. Hence the total conditional expected gain is at most
\[
        O((1+m)^3N^{.65}L^2/N+N^{1.02}L^4/N^2+
                              N^{1.02}L^3/N^2).
\]
In this estimate paths are counted only at their own marked endpoints and with no internal mark. The two bounds apply on the good exposure, so the failure probability can be charged once for the event of any mismatch.

For clarity, if $p_\gamma=\E I_\gamma$, the Poisson approximation error is at most
\[
 2\sum_\gamma p_\gamma\left(p_\gamma+
              \Prb\{I_\xi\ne J_{\xi\gamma}\text{ for some }\xi\ne\gamma\}\right).
\]
One proof uses the immigration and death process of \cite{b46-bb}, with birth rates $p_\gamma$ and unit death rates. Integrate the difference between the mean of an indicator started at a configuration and its stationary mean over time, with a minus sign. Applying the generator gives the indicator minus its stationary mean. The integrated function changes by at most one on adding one point, since its expected survival time is one. In the death term condition on the presence of each point and compare the resulting first difference with the birth term. This gives the displayed bound. The estimates above make it $o(1)$ since $\sum p_\gamma=O(N^{.02})$. Replacing the means by $1/N$ and restoring discarded coordinates costs $o(1)$ by Poisson coupling.
\end{proof}

\section{Determinants at switched pairs}\label{p46:sec6}
Use one fixed colour $i$. For distinct sites $v,w$ let $a_{vw},b_{vw}$ be the two differences of Section~III.4. Write $G=B^{-1}$ where defined. Choose two disjoint lists $x_0,\ldots,x_l$ and $y_0,\ldots,y_l$ of sites. Let $L_x,R_x$ have columns $a_{x_jx_0}, b_{x_jx_0}$, $1\le j\le l$, and similarly for $y$. Put
\[
            M=R_x^tG L_y+(R_y^tG L_x)^t .
\]
The transpose superscript is unrelated to the parameter $t=1/z$. Write $Q_t=\det(I-tD(S))$ with the determinant taken over the commutative Laurent ring in $S$, so this denotes an operator on sites, repeated in each colour. Then $Q_t B$ is polynomial in $t$ with bounded degree and coefficients uniformly bounded in operator norm. It is invertible at zero with determinant of modulus one, since $K(\infty,S)$ is strictly triangular on each component.

\begin{lemma}\label{p46:witness}
For every fixed $l$ the polynomial
\[
                     J_l=\det(Q_t B)^2\det M
\]
has degree at most $C N$ for $N$ sufficiently large depending on $l$, with $C$ independent of $l$. For each fixed $\delta>0$ with probability tending to one some coefficient has modulus at least $e^{-\delta N}$.
\end{lemma}
\begin{proof}\pf{witness}
For polynomiality border two diagonal blocks $Q_t B,(Q_t B)^t$ by the last column of blocks $(Q_t L_y,R_y,0)^t$ in block notation and last row $(R_x^t,L_x^t Q_t^t,0)$. Schur elimination gives the stated polynomial up to sign and the size gives the degree bound. On $|t|\le1/N$ the inverse of $Q_t B$ has uniformly bounded norm, and $|\det(Q_tB)|^{-2}$ is bounded by $(1+C/N)^{2dN}$ using the value at zero. Thus its reciprocal square series through degrees $O_l(\log N)$ has coefficients of size at most $\exp(O_l(\log^2 N))$.

We have
\[
            \Pi B^{-1}=(I-K(1/t,S)\Pi^{-1})^{-1}.
\]
The entries from one marked site to a different one in colour $i$ are sums over the paths of Section~III.5, with products of the $k_{jkh}(t)$ as weights. This is a formal expansion since the zero-cost graph is acyclic. As before put $m=\log_\alpha N$. Given an error tolerance choose $L_0$ large so that except on an event of at most this tolerance all the marked hits have cost at least $m-L_0$. This follows from the string count and symmetry at distinct endpoints.

Choose a finite transition graph as above, now so close in rate that $\log_{\alpha'}N\le(1+.01/l)m$. For a fixed large $H$ there is an integer cost $a\in[\log_{\alpha'}N+H,\log_{\alpha'}N+H+c_1]$ with at least $c_0 N(\alpha')^H$ strings from $i$ to $i$ in that graph. In all subdeterminants through degree $ja$ of order $j\le l$, no hit of cost exceeding
\[
                      la-(l-1)(m-L_0)\le1.02m
\]
can contribute for large $N$. Apply Lemma~\ref{p46:hits} to the whole range. In its independent Poisson model condition first on absence of the low-cost hits. Reserve the chosen finite-graph strings at cost $a$ from $x_j$ to $y_j$ for each $j\ge1$, revealing all other counts first.

At step $j$ each reserved path affects only entry $(j,j)$ of $M$, with coefficient of modulus one multiplying its weight. This follows by expanding the four differences, since the path has the specified distinct endpoints. Its cofactor in the leading $j$ by $j$ determinant is the preceding determinant. Suppose some coefficient through degree $(j-1)a$ of that cofactor has modulus at least $\exp(-O_l(\log^2 N))$, starting with one for $j=1$. Choose $k$ in this range maximizing $|c_k|N^{-D_0k}$ for the cofactor coefficients $c_k$, with $D_0$ a sufficiently large fixed constant. The same subexponential bound holds with enlarged constant, and $|c_{k-r}|\le |c_k|N^{-D_0r}$. Each reserved weight has initial term of modulus at least $N^{-C'}$ after removing $t^a$. Indeed only a fixed finite set of nonzero initial coefficients occurs. After factoring out the initial term the residual series is a product of $O(\log N)$ analytic factors from a fixed list, each one at zero. Its modulus on $|t|=1/N$ is at most two. Thus the contribution per hit to degree $a+k$ has modulus at least $|c_k|N^{-C'}/2$ by Cauchy's estimate and the maximal choice of $k$.

Partition these complex contributions into eight sectors. In one sector the total Poisson mean is at least $c_0(\alpha')^H/8$. Reveal the other sectors. In the chosen sector sample an infinite independent list with probabilities proportional to the means, and use an independent Poisson count to choose its initial segment. Projecting on the central direction, each addition increases the result by at least half the last lower bound. A disk of radius one eighth of that bound permits at most one count. Its probability is $O((\alpha')^{-H/2})$ by the maximal Poisson mass. Induction proves the coefficient bound for $\det M$ with arbitrarily small limiting failure probability. The reciprocal series estimate transfers it to $J_l$. First choose $L_0,H$ for the tolerance and then let $N$ increase. This proves the lemma for each $\delta$.
\end{proof}
\begin{proposition}\label{p46:switch}
Choose $t$ uniformly on a fixed bounded disk of positive radius independently of the permutations. For a uniform distinct pair in the fixed colour and any $\kappa>0$,
\[
           \Prb\{|\det B'|\le e^{-\kappa N}|\det B|\}=o(1).
\]
\end{proposition}
\begin{proof}\pf{switch}
Write $f=N^{-1}\log|\det(Q_t B)|$ and $f_{vw}$ for the same function after a switch. Zeros and poles are null sets. Uniformly for these functions the integral over the given disk of
\[
           \frac1{\pi r^2}\int_{|u-t|<r}|f(u)-f(t)|\,dA(u)
\]
tends to zero as $r\downarrow0$. Indeed each root of the polynomial contributes a translate of $\log|t|$ divided by $N$. For roots in a fixed compact set use continuity of translation in local $L^1$. Distant roots have a uniform gradient bound.

If the probability stays above $\epsilon>0$ along a subsequence, choose a fixed $r>0$ such that with probability at least $\epsilon/2$ the pair satisfies the indicated determinant inequality and both mean oscillations are small, below $\kappa/16$ for $f$ and $\kappa/32$ for $f_{vw}$. The denominator $Q_t$ does not change. The submean inequality on disks of radius $r/2$ gives
\[
       f_{vw}(u)\le f(t)-7\kappa/8,\qquad |u-t|<r/2 .
\]
On at least half this smaller disk $f(u)\ge f(t)-\kappa/2$ by the base mean oscillation bound. This set depends only on the base permutations and $t$.

For fixed $l$ choose the two lists independently and uniformly with replacement. With probability bounded away from zero all $(l+1)^2$ pairs satisfy the preceding conditions and the sites are distinct. Indeed, conditional on the permutations and $t$, write $p$ for the density of allowed ordered pairs. Given the first list, the chance of success is the $(l+1)$st power of the fraction of common neighbours. The expectation of that fraction is at least $p^{l+1}$ by convexity. Apply convexity again and use $\E p\ge\epsilon/3$ for large $N$. Coincidences cost $O_l(1/N)$.

On the common set, each ratio $1-b_{vw}^tG a_{vw}$ has modulus at most $e^{-3\kappa N/8}$. Taking a difference in each of $v,w$ cancels the terms depending on just one variable and gives the entries of $M$. Hence on that set
\[
           \log|J_l|\le C_2 N+\log(l!4^l)-3l\kappa N/8
\]
with $C_2$ independent of $l$, by the norm bound on $Q_t B$ on the enlarged disk. On the other hand Lemma~\ref{p46:witness} gives with probability tending to one a lower bound $-C_3(r)N$ for the average of $\log|J_l|$ on every such set. Indeed for leading coefficient $a$, roots $\xi_j$ and degree $n$ the largest coefficient is bounded by
$2^n |a|\prod_j\max(1,|\xi_j|)$.
The mean of $\log(|u-\xi|/\max(1,|\xi|))$ on any of the sets is bounded below uniformly in $\xi$ by local integrability and the area bound. Use the lemma with $\delta=1$. Choosing $l$ sufficiently large after fixing $r$ gives a contradiction.
\end{proof}

\section{The logarithm and the eigenvalues}\label{p46:sec7}
\begin{proof}[Proof of Theorem~\ref{p46:words}]\pf{words}
We use ordinary matrix trace times the group trace in intermediate logarithms. For almost every shift $z$ the free operator $zI-A$ is injective. Indeed eigenspaces for finitely many distinct eigenvalues form an algebraic direct sum. The addition map on their Hilbert direct sum has zero kernel, so its polar decomposition bounds the sum of their trace dimensions by $b$. In particular only countably many eigenvalues can have positive trace dimension. The free rank theorem \cite{b46-msy} even gives integer dimensions. Elimination in \eqref{p46:shift} and triangularity then give injectivity of every free diagonal block. For the latter step the first diagonal block must be injective, hence invertible over the affiliated operators, and one continues by elimination.

Fix such a shift satisfying also the conditions of Section~III.2. For a branching block let $T=Q(S)B$ with the scalar denominator of \eqref{p46:eq}. This is a fixed group polynomial matrix. The Cauchy transform of $T^*T$ is algebraic by the free group power series theorem of Sauer \cite{b43-sau}. In a sufficiently small punctured interval Stieltjes inversion gives either zero density or a convergent Puiseux series with leading power $x^\beta$, $\beta>-1$ by integrability. There are no other branch points or poles in the interval. As injectivity excludes an atom at zero, the free singular law of $T$ has mass $O_z(h^\gamma)$ in $[0,h]$ for some $\gamma>0$ (take $\gamma=2+2\beta$ in the second case). In particular the free logarithm is finite. The bounded invertibility of $Q$ on the circle transfers this assertion to the free block.

We detail the finite approximation used to integrate down to polynomial scales. Write $\nu_N,\nu$ for the normalized spectral laws of the Hermitian dilations of $T$ and its free counterpart, supported in $[-M_0,M_0]$. For any polynomial $f$ of degree $l\ge1$, with supremum norm there,
\begin{equation}\label{p46:compare}
        \left|\E\int f\,d\nu_N-\int f\,d\nu\right|
                   \le C l^4\|f\|_\infty/N .
\end{equation}
In the interpolation argument of \cite[Lemma 7.1]{b43-hh} use word length $L=O(l)$, including the common letter. Each trace pattern of a walk with $v$ distinct sites and $h_i$ distinct consistent matches in each colour, including $\sigma$, has factor
$(N)_v/(N\prod_i(N)_{h_i})$
in falling factorials. Connectivity gives $v\le1+\sum h_i$. Consequently for $N>L$ the difference in \eqref{p46:compare} before taking absolute values is $P(1/N)/R(1/N)$ where
\[
          R(x)=\prod_{i=0}^d\prod_{j=0}^{L-1}(1-jx),
        \qquad \deg P\le (d+1)L,\qquad P(0)=0 .
\]
The zero follows also by exposing a fixed reduced nonempty word. The chance of any repeat from a given start is $O_L(1/N)$, so its normalized trace tends to zero in mean absolute value. This proves moment convergence in probability.

On $[0,1/n_0]$ with $n_0=\lceil C_4 l^2\rceil$ and $C_4$ large, $1/2\le R\le1$. On the reciprocal integer grid $|P|\le 2\|f\|_\infty$. Its mesh is at most $1/n_0^2$. Markov's inequality bounds the derivative by $2n_0((d+1)L)^2$ times the supremum of $|P|$ on the interval. Taking $C_4$ large absorbs the interpolation error, giving $\sup |P|\le4\|f\|_\infty$. Apply the derivative bound from zero. Smaller $N$ satisfy \eqref{p46:compare} by the trivial bound.

Apply \eqref{p46:compare} to the Bernstein polynomial of degree $\lfloor N^{1/8}\rfloor$ of a cutoff equal to one on $[-h,h]$ and falling linearly to zero at $\pm 2h$. The uniform error is $O(1/(h\sqrt l))$ by the binomial variance. Since $s_j(T)\le\|Q(S)\|s_j(B)$, adjusting constants gives
\[
  \E\,\frac{\#\{j:s_j(B)\le h\}}{dN}
           \le C_z(h^\gamma+N^{-1/32}),\qquad N^{-1/32}\le h\le1.
\]
The singular laws of $B$ converge weakly in probability by moment convergence and uniform Laurent approximation of $K$ on the circle. Integrating the last estimate against $dh/h$ up to a fixed small cutoff and using monotonicity below $N^{-1/32}$ gives convergence of the normalized logarithm clipped below at $N^{-a}$ for any fixed $a>0$. Indeed the remaining length in logarithmic scale is at most $a\log N$ and the mass at $N^{-1/32}$ decays by a power. By Proposition~\ref{p46:second}, the sum omitting just the smallest singular value, divided by $dN$, therefore converges in probability to the free logarithm with normalized trace.

Now draw $t$ on a bounded disk. The preceding convergence holds jointly by bounded convergence of the failure probabilities. For the omitted value, fix $\epsilon>0$ and $0<\kappa<\epsilon$. At each admissible shift choose $a_1$ as in Proposition~\ref{p46:second}. Outside the joint small event there, if $s_1(B)<e^{-\epsilon N}$ then $s_1(B')>N^{-a_1}$ for large $N$. Outside the exceptional event of Proposition~\ref{p46:switch} applied in reverse, the inverse formula for a rank one change gives
\[
              \|B^{-1}\|\le N^{a_1}+2 N^{2a_1}e^{\kappa N}.
\]
This contradicts the assumed bound on $s_1(B)$. More precisely the probability at fixed $t$ of the small value together with the good reverse ratio tends to zero. Integrate this probability and add the reverse ratio error, using invariance under switching. This avoids any uniformity assumption on $a_1$.

For a monomial cycle, triangular elimination reduces the logarithm to that of $I-c(z)U$ with a permutation product $U$ and the product $c$ of the scalar coefficients along the cycle. Conditional on $S$, $U$ is uniform since each private letter occurs once. Its free version is Haar since the word has infinite order. The nonzero rational function $c$ vanishes at infinity by acyclicity there. Hence $|c(z)|\ne1$ almost everywhere and the logarithm converges by continuity on the circle. The same continuity argument applies to $zI-D(S)$.

Summing \eqref{p46:shift} and dividing by $bN$ gives convergence of the logarithmic potentials jointly in probability with the shift on bounded disks, using exhaustion away from zero and the change of variable $z=1/t$. All eigenvalues lie in a fixed disk by the finite expansion of \eqref{p46:model}. The potentials are averages of translates of $\log|z|$, hence uniformly bounded in local $L^2$ by Jensen's inequality. The convergence is thus in expected local $L^1$. Taking distributional Laplacians proves convergence against smooth compactly supported tests in probability. The common support bound gives weak convergence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p46:one}]\pf{one}
Take $C=0$, with columns of $V$ equal to $b_i$ and rows of $W$ equal to $c_i$. Inverting each independent permutation preserves the joint law, and inversion of the corresponding free generators preserves the trace.
\end{proof}

\begin{corollary}\label{p46:basis}
Theorem~\ref{p46:words} holds after substituting words which are part of a free basis in a larger independent permutation tuple. In particular, for two independent uniform permutations $U,V$ and arbitrary scalar Laurent polynomials $f,g,h$, the empirical eigenvalue law of
\[
             f(UV)+g(UV)U h(UV)
\]
converges in probability to the corresponding Brown measure.
\end{corollary}
\begin{proof}\pf{basis}
A basis change acts bijectively on tuples in every finite group, the inverse word substitution giving its inverse. It preserves product uniform measure. In the limit it preserves the trace by the reduced word test. Apply the theorem to the selected coordinates. In the example $(UV,U)$ is a basis since $V=U^{-1}(UV)$ and the substitutions are inverse in both orders.
\end{proof}

\begin{research}\label{question-3}
For the full class of Theorem~\ref{p46:words}, do the empirical eigenvalue laws converge almost surely along the whole sequence for independent draws at each size? The estimate at the smallest singular value is integrated over the shift and gives no summable error bound.
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{IV}{Weighted lifts, fixed determinants and Schreier covers}{unitIV}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{IV:proof:#1}\ignorespaces}
\newcommand{\route}[1]{\ref{IV:#1}, \hyperref[IV:proof:#1]{proof on p.~\pageref*{IV:proof:#1}}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\law}{\mathcal L}

\section{Independent matchings on a directed graph}

Replace each vertex of a directed graph by $N$ vertices and each arrow by a uniform matching between the corresponding fibres. Giving each arrow its own independent matching produces a matrix whose blocks are sums of independent weighted permutations. Walks on the universal cover determine the limiting singular value law. For the eigenvalues, even one exponentially small singular value of a shifted matrix can change the answer.

Let $D$ have vertices $1,\dots,b$ and arrows $e:j\to i$ of weights $c_e$. Loops and parallel arrows are allowed. Put
\[
 A_N=\sum_{e:j\to i}c_e E_{ij}\otimes P_e,\qquad
 A=\sum_{e:j\to i}c_e E_{ij}\otimes u_e ,
\]
where the $P_e$ are independent uniform permutation matrices of order $N$ and the $u_e$ are free Haar unitaries. We use the normalized matrix trace times the group trace, denoted by $\tau$. The Brown measure $\mu_A$ is characterized by
\[
 U_A(z)=\tau\log|A-zI|,\qquad \mu_A=(2\pi)^{-1}\Delta_z U_A
\]
in distributions \cite{brown}. The trace counts closed walks whose edge words reduce to the identity. This is the trace on the universal cover, averaged over the base vertices.

\begin{maintheorem}\label{IV:lifts}
For every fixed $D$ and $c_e\in\overline{\mathbb Q}$, the probability measure assigning mass $1/(bN)$ to each eigenvalue of $A_N$, with algebraic multiplicity, converges weakly in probability to $\mu_A$.
\end{maintheorem}

\begin{corollary}\label{IV:sumlaw}
For fixed $d\ge2$ the limiting eigenvalue law of $P_1+\cdots+P_d$ has planar density
\[
 \frac{d^2(d-1)}{\pi(d^2-|z|^2)^2}\,{\bf1}_{\{|z|\le\sqrt d\}}.
\]
For disjoint finite $J_1,\ldots,J_k$ and algebraic $a_j$, the limiting law of $\prod_{\ell=1}^k\big(\sum_{j\in J_\ell}a_jP_j\big)$ is the Brown measure of the same product in free Haar unitaries.
\end{corollary}

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Directed lifts & Brown measure for every weighted base as above, Theorem~\route{lifts}. Sums and products, Corollary~\route{sumlaw}.\\
Paths and feedback & Shared factors in polynomials and rational functions, Theorem~\route{feedback} and Corollary~\route{formulas}.\\
Determinants & Convergence at a fixed algebraic matrix, Theorem~\route{bip}.\\
Cofinal towers & One nested sequence for all free bases and all admissible tests, Corollary~\route{chain}.\\
Small singular values & Polynomial control of the second and subexponential control of the first, Proposition~\route{small}.\\
Permutation constraints & Counting with one matching pinned at finitely many points, Lemma~\route{pinned}.\\
Logarithmic potential & Uniform control away from a real algebraic set, Lemma~\route{potential}.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Related work.}
Basak, Cook and Zeitouni \cite{bcz} proved a circular law for sums of independent permutations in a growing degree range. He and Huang \cite{b43-hh} proved the oriented Kesten--McKay law for a uniform regular digraph at fixed degree. The matching law here gives different probabilities to graphs according to their edge colourings. For example, on a simple bipartite support of degree two each component admits two ordered decompositions.

The transposition estimate, entropy argument for atoms, finite field reduction of a determinant of inverse differences and polynomial comparison in this paper follow the strategy of \cite[Sections 3--7]{b43-hh}. We give the details for independent edge permutations. Even the limiting one-coordinate laws can vary between fibres. The perfect matchings allow any one incidence of a row to be treated as the dependent variable. Theorem~\ref{IV:feedback} then allows arbitrarily many visits to the same edge. A second issue occurs when a transposition changes only one edge. The row and column locations then depend on the permutation being tested. We keep that dependence in the finite field count.

\section{Square bipartite lifts}\label{IV:section:bip}

Use $b$ column vertices and $b$ row vertices. An edge $e$ from column $j$ to row $i$ contributes $c_e P_e$ to block $(i,j)$ of $B_N$, where $c_e\ne0$. Write $W_{ij}=\sum_{e:j\to i}c_e$ and let $B$ be the corresponding matrix with free Haar entries in place of the permutations. We count incidences with multiplicity. A connected graph in which every edge belongs to a perfect matching will be called matching covered. A pair of vertices connected by two edges counts as a cycle.

\begin{maintheorem}\label{IV:bip}
Suppose the graph is matching covered, is not a cycle, has algebraic weights and $\det W\ne0$. Then
\[
 \frac1{bN}\log|\det B_N|\ \xrightarrow{\ \Prob\ }\ \tau\log|B|>-\infty .
\]
Here a zero determinant gives $-\infty$. If the minimum degree is at least three, the two estimates in Proposition~\ref{IV:small} hold as well.
\end{maintheorem}

Consider a degree-two row adjacent to distinct columns. Solving its equation eliminates that row and one column. Every edge from the eliminated column elsewhere moves to the other column. The permutation on each moved edge is multiplied on the right by the same permutation. Conditional on the pivot row these products are again independent uniform permutations. The finite field argument will need two free slots after one slot has been prescribed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,every node/.style={font=\small},
v/.style={circle,draw=MidnightBlue,fill=white,minimum size=6mm,inner sep=0pt},
r/.style={rectangle,draw=black,fill=black!5,minimum height=6mm,minimum width=6mm,inner sep=0pt},
a/.style={->,line width=.75pt,MidnightBlue},m/.style={->,line width=1.2pt,BrickRed}]
\node[v] (x) at (0,2.8) {$x$};\node[v] (y) at (0,0) {$y$};
\node[r] (i) at (3.9,1.4) {$i$};\node[r] (k) at (3.9,3.2) {$k$};
\node[r] (l) at (3.9,-.4) {$l$};
\draw[m] (x)--node[sloped,above]{$aP$}(i);
\draw[m] (y)--node[sloped,below,pos=.74]{$b'Q$}(i);
\draw[a] (x)--node[above]{$cR$}(k);
\draw[a] (x) to[bend right=9] node[above,sloped,pos=.27]{$dS$} (l);
\draw[->,thick] (4.7,1.4)--node[above]{$x=-\frac{b'}a Ty$}node[below]{$T=P^{-1}Q$}(7.4,1.4);
\node[v] (yy) at (8.25,1.4) {$y$};
\node[r] (kk) at (12.8,3.2) {$k$};\node[r] (ll) at (12.8,-.4) {$l$};
\draw[a] (yy)--node[sloped,above]{$-(b'c/a)\,RT$}(kk);
\draw[a] (yy)--node[sloped,below]{$-(b'd/a)\,ST$}(ll);
\end{tikzpicture}
\caption{Elimination of a row of degree two. The pivot contributes $N\log|a|$ to the log determinant. The two blue arrows share $T$, yet their new permutations remain independent, even conditionally on $T$. Edges already at $y$ are unchanged.}
\label{IV:fig:pivot}
\end{figure}

\begin{lemma}\label{IV:reduce}
In Theorem~\ref{IV:bip} it suffices to treat minimum degree at least three and the single edge.
\end{lemma}
\begin{proof}\proofmark{reduce}
An edge at a vertex of degree one belongs to every perfect matching. Connectedness and the matching condition then force a single edge. Two parallel edges exhausting a row force the adjacent column to have no other neighbours, giving the excluded cycle. Otherwise apply Figure~\ref{IV:fig:pivot} or its transpose. The reduced graph is connected by contraction. Every retained or moved edge still belongs to a matching obtained by contracting an old matching. Both row degrees away from the pivot and the merged column degree are at least two, and $|E|-2b$ is preserved. Thus a graph of minimum degree two with some higher degree cannot reduce to a cycle. The base determinant changes by the nonzero pivot factor up to sign.

For free Haar variables the same replacements are changes of free basis, multiplying unused generators by a word in the two pivot generators. Block elimination factors the matrix into elementary triangular factors and a block diagonal matrix. Multiplicativity of the Fuglede--Kadison determinant \cite{fk} gives the same identity as in finite dimensions, with $b\tau\log|B|$ equal to $\log|a|$ plus the reduced expression with $b-1$ in place of $b$. Triangular shears have determinant one, for example by scaling their off-diagonal block to zero by similarity. A single edge has log determinant $\log|c_e|$ in both models.
\end{proof}

Write $s_1\le s_2\le\cdots$ for the singular values of $B_N$. Until Section~\ref{IV:sec:limits} assume that the base is matching covered of minimum degree at least three with $W$ invertible.

\begin{proposition}\label{IV:small}
For some constant $K$ and every $\epsilon>0$,
\[
 \Prob\{s_2\le N^{-K}\}=o(1),\qquad
 \Prob\{s_1\le e^{-\epsilon N}\}=o(1).
\]
The first bound holds for arbitrary nonzero complex edge weights. The second assumes algebraic weights.
\end{proposition}

\section{Entropy on the fibres}

We regard each lifted row as a tuple of column positions, one for each incident edge. Write $d_j$ for a column degree and $k_i$ for a row degree. All constants may depend on the fixed base and weights.

\begin{lemma}\label{IV:unique}
Given a deterministic set $F$ of boundedly many lifted rows, with probability $1-o(1)$ every set $S$ of $s$ column positions, $1\le s\le\delta N$, meets at least $s/2$ rows outside $F$ in exactly one incidence. Here $\delta>0$ can be chosen independently of $N$.
\end{lemma}
\begin{proof}\proofmark{unique}
For fixed $S$ expose the $m=\sum_jd_j|S_j|\ge3s$ incident row positions, edge by edge, where $S_j$ denotes the part in fibre $j$. Each exposure hits $F$ or a previously seen row with conditional probability at most $(|F|+m)/(N-s)$. If fewer than $s/2$ rows are singletons outside $F$, at least $(m-s/2)/2\ge5s/4$ hits of these kinds occur. Summing over exposure patterns and sets gives a bound $\sum_{s\le\delta N}(C s/N)^{s/4}$, which tends to zero for small fixed $\delta$.
\end{proof}

For a labelling of the columns by a finite alphabet, let $\mu_j$ be its empirical law in column $j$ and $\nu_i$ the empirical joint law of the tuples in row $i$. The marginal at edge $e:j\to i$ is $\mu_j$. Write $H$ for Shannon entropy with natural logarithms.

\begin{lemma}\label{IV:types}
With probability $1-o(1)$, simultaneously for all labellings with at most $\lfloor\log\log N\rfloor$ symbols,
\begin{equation}\label{IV:entropy}
 \sum_i H(\nu_i)\ \ge\ \sum_j(d_j-1)H(\mu_j)-o(1).
\end{equation}
For any fixed alphabet the error may be taken to be $C\log N/N$.
\end{lemma}
\begin{proof}\proofmark{types}
Write $M(\mu)=N!/\prod_x(N\mu(x))!$. For prescribed types the expected number of labellings is
\[
 \prod_j M(\mu_j)^{1-d_j}\prod_i M(\nu_i).
\]
Indeed each edge independently permutes its input labelling uniformly within the corresponding type. For alphabet size $a$ and maximum degree $D$, the logarithm differs from $N$ times the entropy difference by $O(a^D\log N)$. The logarithm of the number of type lists satisfies the same bound. A union bound proves both assertions.
\end{proof}

\begin{lemma}\label{IV:anti}
For some $K_0$, with probability tending to one every unit vector $v$ with $\|B_Nv\|\le N^{-K_0}$ satisfies
\[
 \max_j\sup_{w\in\C}\frac1N\#\{t:|v_{j,t}-w|\le N^{-K_0}\}=o(1).
\]
The same holds for $B_N^*$ on the row fibres.
\end{lemma}
\begin{proof}\proofmark{anti}
We give the proof for $B_N$. Transposition and conjugation preserve the hypotheses. Work on the two preceding events with $F$ empty.

\emph{A common scale.}
Put $S_r=\{(j,t): |v_{j,t}|\ge r\}$. Choose $C>1$ large compared with the ratio of the largest absolute row sum of weights to the smallest edge modulus $a$. If $r\ge4N^{-K_0}/a$, a row with one incidence in $S_r$ must meet $S_{r/C}\setminus S_r$ as well. Otherwise its modulus exceeds the error. With $D$ the maximum degree,
\[
 |S_{r/C}|\ge (1+1/(2D))|S_r|\quad (1\le |S_r|\le\delta N).
\]
Choose $\beta>0$ with $C^\beta<1+1/(2D)$, put $K_0=2+1/\beta$ and maximize $r^\beta |S_r|$ at $h$. Since $\|v\|_\infty\ge(bN)^{-1/2}$, we have $h\ge (bN)^{-1/2-1/\beta}$. The growth inequality now forces $|S_h|>\delta N$, and $|S_{Rh}|\le bNR^{-\beta}$ for $R\ge1$.

\emph{Limiting equations.}
If the assertion fails, take a sequence of offending vectors, divide by $h$, and pass to weak limits of the empirical laws in every fibre and row tuple. The tail bound gives tightness. Denote the limiting laws again by $\mu_j,\nu_i$. At least one $\mu_j$ has an atom, since the offending disks have radii tending to zero and their centres stay bounded. Some fibre has positive mass on $|z|\ge1$. A tuple $(X_e)_{e\sim i}$ with law $\nu_i$ satisfies
\[
 \sum_{e\sim i} c_e X_e=0,\qquad \law(X_e)=\mu_{j(e)} .
\]
Inequality \eqref{IV:entropy} holds without error after any fixed finite Borel quantizations of the columns with null boundaries. This follows by applying Lemma~\ref{IV:types} before taking limits. We may use a different quantization in each column.

\emph{Deleting an incidence.}
Fix a perfect matching and let $e_i$ be its edge at $i$. For quantized variables, with brackets denoting the cell containing a variable, \eqref{IV:entropy} reads
\begin{equation}\label{IV:deficit}
 \sum_i D_{\rm KL}\left(\law([X_f]:f\sim i,\ f\ne e_i)
 \,\middle\|\,\bigotimes_{f\sim i,\ f\ne e_i}\law([X_f])\right)
 \ \le\ \sum_i H([X_{e_i}]\mid [X_f],\ f\ne e_i).
\end{equation}
Here $D_{\rm KL}$ denotes relative entropy. Each column has been deleted once. This is why the inequality remains useful when its marginal laws differ.

Use a translated dyadic grid of mesh $2^{-m}$ in a box of radius $2^m$ with one outside cell. Choose the translation to avoid marginal mass on the boundaries. When the retained entries are inside, the equation confines the deleted coordinate to a disk of radius $O(2^{-m})$ given their cells, so only boundedly many cells are possible. Outside, entropy is $O(m)$ and the exceptional probability is $O(2^{-m\beta})$. The right side of \eqref{IV:deficit} stays bounded. Each projected tuple therefore has a law absolutely continuous with respect to the product of its marginals. Indeed any Borel set can be approximated in both measures by unions of grid cells, and the binary relative entropy for the set is bounded by the same bound by the log-sum inequality. Every edge can be deleted since it belongs to some perfect matching.

\emph{Atoms.}
If the deleted variable takes an atomic value, the others must all take atomic values almost surely on that event. Under the product measure, fixing all but one retained coordinate forces that last coordinate to a single value, with zero mass on its nonatomic part. Apply absolute continuity and sum over the atoms of the deleted variable. Thus the indicators of taking an atomic value coincide within each row. Connectedness gives one common probability $\alpha$. Apply \eqref{IV:entropy} to these indicators by approximation with continuity sets. It gives $b H_2(\alpha)\ge (|E|-b)H_2(\alpha)$ for binary entropy $H_2$. Since $|E|\ge3b$ and some fibre has an atom, $\alpha=1$.

Now the right side of \eqref{IV:deficit} tends to zero. In each row take a finite set of retained tuples of mass $1-\eta$ or more. On this set the cells eventually distinguish all tuples and determine the deleted entry. Conditioning on membership costs at most $H_2(\eta)$ for small $\eta$. On the complement the preceding cell bound costs $O(\eta)+o(1)$. Let $\eta\downarrow0$. Hence any tuple obtained by deleting one entry has independent coordinates.

At a row choose one entry as output. The other entries are independent, and the output is independent of each one separately, since the row has at least three entries. Conditioning on two distinct possible values of an input would give two equal translates of a probability law by different vectors, which is impossible on $\C$. All marginals are point masses. Their values solve $Wv_0=0$, contradicting the mass on $|z|\ge1$.
\end{proof}

\section{Finite field counts with prescribed images}\label{IV:sec:count}

In this section the nonzero weights and the invertible $W$ are over a fixed prime field $\F_p$. Fix $r\ge1$, $V=\F_p^r$ and $q=p^r$. View $Z$ as a $bN$ by $r$ matrix with rows in $V$. Consider
\begin{equation}\label{IV:eq:rhs}
 B_N Z=Y ,
\end{equation}
where $Y$ has bounded support in the lifted rows and its sum in each fibre is zero. Every solution has sum zero in each column fibre, by invertibility of $W$.

\begin{lemma}\label{IV:balance}
With probability $1-o(1)$ every solution of \eqref{IV:eq:rhs} of column rank $r$ has, in each fibre, symbol counts differing from $N/q$ by at most $C\sqrt{N\log N}$. The estimate is uniform for deterministic $Y$ with a fixed support bound.
\end{lemma}
\begin{proof}\proofmark{balance}
Use Lemmas~\ref{IV:unique} and \ref{IV:types}, taking $F=\supp Y$. For any matching the conditional entropy on the right of \eqref{IV:deficit} is now $O(\log N/N)$, because the equation determines the missing entry except on boundedly many rows. Include the error from Lemma~\ref{IV:types}. Pinsker's inequality gives, after any one deletion, total variation distance $O(\sqrt{\log N/N})$ from the product law.

Along a limiting sequence every deleted entry consequently has the law of the weighted sum of the other entries, with those entries independent. The entropy of that sum is at least the entropy of each summand. Varying the deletion gives equality throughout a row. To see its force, let $U,T$ be independent summands, with $T$ possibly the sum of several others. Equality $H(U+T)=H(U)$ implies independence of $U+T$ and $T$. The law of $U$ is invariant under all differences of points of $\supp T$. Applied to each pair of retained entries, this identifies the linear spans of their support differences and makes each law uniform on a coset of that span. Here scalars are nonzero in the prime field, and every pair can be retained. Connectivity gives one subspace $V_0$. Modulo $V_0$, the coset representatives solve the base system, so all are zero. If $V_0$ were proper, only $o(N)$ positions would be outside it. Full column rank gives at least one, and Lemma~\ref{IV:unique} gives a row outside $F$ with exactly one, contradicting \eqref{IV:eq:rhs} modulo $V_0$.

Thus all marginals approach the uniform law. Let $\rho$ be the maximum modulus of their nontrivial Fourier coefficients. The approximate product law and the equation give
$\rho\le \rho^2+O(\sqrt{\log N/N})$, since at least two inputs remain after deletion. Fourier inversion proves the bound.
\end{proof}

\begin{lemma}\label{IV:pinned}
Prescribe boundedly many distinct matches on one edge, with distinct endpoints in each fibre. For any deterministic $Z$ with the counts of Lemma~\ref{IV:balance} and zero sums in all fibres,
\[
 \Prob\{B_N Z=Y\mid\text{prescribed matches}\}
       =(1+o(1))q^{b(1-N)}
\]
uniformly in the prescriptions, $Z$ and $Y$. Empty prescriptions are allowed.
\end{lemma}
\begin{proof}\proofmark{pinned}
Treat a single base row of degree $k$. At each free slot first put an independent uniform element of $V$. Condition on the prescribed counts for each edge, subtracting any pinned symbols. This gives the required distribution of the row. Before conditioning, the $N$ equations hold with probability $q^{-N}$, since even a pinned row has at least two free entries. Given the equations, the rows are independent uniform points of affine hyperplanes in the free entries.

Form the vector of counts of the nonzero symbols at each of the $k$ edges, including fixed symbols. Its dimension is $s=k(q-1)$. For an ordinary row with right side zero the one-row mean and covariance are the same with or without its equation. Indeed the coordinates on the hyperplane are pairwise independent and uniform. The covariance $\Sigma$ is positive definite, with blocks $q^{-1}I-q^{-2}{\bf1}{\bf1}^t$. Only boundedly many rows are exceptional.

The unconditioned ordinary count increments generate $\Z^s$ by differences. With the equation they generate a sublattice of index $q$. To see this, write an annihilating character as a product $\prod_e f_e(x_e)$ with $f_e(0)=1$. It is one whenever $\sum c_e x_e=0$. Substituting $y_e=c_e x_e$ and using two and then three active slots shows that $f_e(x)=\chi(c_e x)$ for one additive character $\chi$ of $V$. There are $q$ such characters. The increments include zero, so the lattice is precisely the kernel of the weighted sum of symbols. The target counts are in the required translate even after fixing the exceptional rows, since total weighted sums agree with the total right side.

For clarity, at a target $N\mu+v$ with $|v|=O(\sqrt{N\log N})$, ordinary sums of these increments have point probability
\[
 (1+o(1))\,\frac{h}{(2\pi N)^{s/2}\sqrt{\det\Sigma}}\,
       \exp\left(-\frac{v^t\Sigma^{-1}v}{2N}\right)
\]
on the proper lattice, where $\mu$ is the ordinary mean and $h$ is its lattice index. Indeed tilt the finite law by $\exp(\theta\cdot x)$ so the tilted mean equals the target divided by $N$. The inverse function theorem gives $\theta=\Sigma^{-1}v/N+O(|v/N|^2)$. Undoing the tilt gives the displayed exponent with error $O(|v|^3/N^2)=o(1)$. In Fourier inversion the modulus reaches one precisely at the $h$ annihilating characters. Off fixed neighbourhoods it is uniformly below one for small tilts. Near each character the centred characteristic function at $t/\sqrt N$, raised to power $N$, tends to $\exp(-t^t\Sigma t/2)$ and is bounded by $\exp(-c|t|^2)$. The phases agree on the target lattice. This proves the formula. Removing boundedly many rows and shifting the target by their realized counts changes the Gaussian factor by $1+o(1)$.

Consequently conditioning on the equations multiplies the count probability by $q(1+o(1))$. Bayes' rule gives $q^{1-N}(1+o(1))$ for this base row. Multiply over the independent rows.
\end{proof}

\section{A transposition and its inverse entries}

Fix one edge from column $j$ to row $i$ with weight $c$, and denote by $\sigma$ its map from row positions to column positions, so $(Pv)_s=v_{\sigma(s)}$. For row indices $s,t$ let $a_{st}$ be their basis difference in row fibre $i$ and $b_{st}$ the difference at $\sigma(s),\sigma(t)$ in column fibre $j$. Exchanging the two images gives
\begin{equation}\label{IV:swap}
 B'=B_N-c a_{st} b_{st}^{\,t}.
\end{equation}
Here $t$ as a superscript denotes transpose without conjugation. For fixed $s,t$ the new matrix has the old law.

\begin{lemma}\label{IV:inverse}
Over $\F_p$ the probability of singularity is at most $1/(p-1)+o(1)$. For disjoint lists $x_0,\ldots,x_\ell$ and $y_0,\ldots,y_\ell$ of distinct row positions let $L_x$ have columns $a_{x_hx_0}$, $1\le h\le\ell$, and let $R_x$ have columns $b_{x_hx_0}$. Define $L_y,R_y$ likewise. On invertibility write $G=B_N^{-1}$. Then
\[
 \Prob\{\det B_N\ne0,\ \det(R_x^t G L_y+(R_y^t G L_x)^t)=0\}
       \le (p-1)^{-1}+o(1)
\]
for fixed $\ell$, uniformly in the two lists.
\end{lemma}
\begin{proof}\proofmark{inverse}
For $r=1$, $Y=0$, discard the exceptional event in Lemma~\ref{IV:balance}. There are at most $p^{b(N-1)}$ balanced-sum vectors to count. Lemma~\ref{IV:pinned} bounds the expected number satisfying the counts and equation by $1+o(1)$, while any nonzero kernel contributes at least $p-1$ on the retained event.

Next use $Y=(L_x,L_y)$ and $r=2\ell$. On invertibility its solution $Z=(Z_x,Z_y)$ has rank $r$. Discard the exceptional event of Lemma~\ref{IV:balance} \emph{before} exposing the images of the two lists. Given those images, the map
\[
 Z\longmapsto R_x^t Z_y+(R_y^t Z_x)^t
\]
on all matrices with zero fibre sums is onto. Set $Z_x=0$, put the desired rows in $Z_y$ at the images of $x_h$, $h\ge1$, and compensate at an unused position in the same fibre. A uniform matrix of order $\ell$ over $\F_p$ is singular with probability at most $\sum_{h=1}^\ell p^{-h}$. Apply Lemma~\ref{IV:pinned} to the corresponding fraction of the $q^{b(N-1)}$ possible matrices and average over the images.
\end{proof}

\begin{lemma}\label{IV:rectangle}
For algebraic edge weights and any $\kappa>0$, a uniform ordered pair $s\ne t$ independent of the permutations satisfies
\[
 \Prob\{\det B_N=0\}+
 \Prob\{\det B_N\ne0,\ |1-c b_{st}^tG a_{st}|\le e^{-\kappa N}\}=o(1).
\]
\end{lemma}
\begin{proof}\proofmark{rectangle}
Work over a number field $K$ containing the weights. Choose an integer $m$ clearing denominators and write $D=mB_N$. Call a distinct pair bad on either event in the assertion. Suppose every cross pair of the two lists in Lemma~\ref{IV:inverse} is bad and $B_N$ is invertible. Taking mixed differences of $b_{st}^tG a_{st}$ gives
\[
 M= R_x^tG L_y+(R_y^tG L_x)^t,\qquad |M_{hk}|\le4|c|^{-1}e^{-\kappa N}.
\]
In fact, writing $g(s,t)=b_{st}^tG a_{st}$ gives
$M_{hk}=g(x_h,y_0)+g(x_0,y_k)-g(x_h,y_k)-g(x_0,y_0)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
\foreach \i in {0,1,2,3}{
\node at (-.55,-.68*\i) {$x_{\i}$};
\node at (.93*\i,.56) {$y_{\i}$};
\foreach \j in {0,1,2,3}{\fill[MidnightBlue!65] (.93*\j,-.68*\i) circle (1.7pt);}}
\draw[BrickRed,thick] (0,0) rectangle (2.79,-1.36);
\foreach \x/\y/\v in {0/0/-,0/-1.36/+,2.79/0/+,2.79/-1.36/-}
 \node[fill=white,text=BrickRed,inner sep=.6pt] at (\x,\y) {$\boldsymbol{\v}$};
\draw[->,thick] (3.4,-.9)--(4.9,-.9);
\node at (6.6,-.83) {$\displaystyle\begin{pmatrix}
 *&*&*\\ *&*&\textcolor{BrickRed}{M_{23}}\\ *&*&*
 \end{pmatrix}$};
\draw[->,thick] (8.22,-.9)--(9.4,-.9);
\node at (11.3,-.88) {$\displaystyle\det\begin{pmatrix}
 D&0& L_y\\ 0&D^t&R_y\\ R_x^t&L_x^t&0
 \end{pmatrix}$};
\node at (1.4,-2.65) {bad pairs};
\node at (6.6,-2.65) {mixed differences};
\node at (11.3,-2.65) {algebraic integer};
\end{tikzpicture}
\caption{For $\ell=3$, the four signed entries give $M_{23}$. The determinant on the right uses two copies of the large matrix for every $\ell$. Its arithmetic cost grows at a fixed exponential rate, while the gain from small entries grows with $\ell$.}
\label{IV:fig:rect}
\end{figure}

Let $\mathcal D$ denote the bordered determinant in Figure~\ref{IV:fig:rect} for general $\ell$. Schur complementation gives $\mathcal D=(\det D)^2\det(-M/m)$. For every embedding, Hadamard's inequality bounds $|\mathcal D|$ by $C_\ell C^N$ with $C$ independent of $\ell$. Indeed only $O(\ell)$ rows are changed by the borders, with all other row norms uniformly bounded. At the given embedding we gain an extra factor $e^{-\ell\kappa N}$ by the Schur formula, enlarging $C_\ell,C$ if necessary. Choose $\ell\kappa>[K:\mathbb Q]\log C$. The absolute norm of $\mathcal D$ is less than one for large $N$, so $\mathcal D=0$. Thus on a bad rectangle $(\det D)\mathcal D=0$, including the singular case.

There are arbitrarily large prime fields to which the weights reduce, preserving the nonvanishing of $m$, the weights and $\det W$. For example, write the field using an integral primitive element, clear finitely many denominators and use prime divisors of the values of its minimal polynomial. Infinitely many occur, since for an integer polynomial $f$ with $f(0)=a\ne0$, $f(aLt)/a$ is integral and congruent to one modulo $L$ and has unbounded absolute value if $f$ is nonconstant. Exclude primes dividing the denominators or the relevant norms. In each such field the same border formula and Lemma~\ref{IV:inverse} bound the probability of a bad rectangle by $2/(p-1)+o(1)$. First let $N$ and then $p$ tend to infinity.

Set the diagonal pair indicators to zero. Conditional on the permutations, two applications of Jensen's inequality bound the probability of a bad rectangle on independent uniform lists from below by the bad pair density to power $(\ell+1)^2$. Repeated indices cost $O_\ell(1/N)$. One more application of Jensen proves the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{IV:small}]\proofmark{small}
Take $s,t$ uniformly distinct. Choose a least right singular vector $v$ using the original permutations and a least left singular vector $u$ using the switched permutations. From \eqref{IV:swap},
\[
 |c|\,|u^*a_{st}|\,|b_{st}^t v|\le s_1(B_N)+s_1(B').
\]
For $K>2K_0+1$ the event that both minima are at most $N^{-K}$ has probability $o(1)$. Indeed either the input difference or the output difference must be at most $N^{-K_0}$. For the former, condition on the original permutations, so the two images are a uniform distinct pair. For the latter, condition on the switched permutations, which are independent of $s,t$. Apply Lemma~\ref{IV:anti} in each case. Since $s_1(B')\le s_2(B_N)$ by the rank-one change, this proves the first assertion.

For algebraic weights, whenever $s_1(B_N)>N^{-K}$ and the pair is good in Lemma~\ref{IV:rectangle} with $\kappa=\epsilon/2$, the inverse formula gives
$\|(B')^{-1}\|\le N^K+2|c|N^{2K}e^{\epsilon N/2}<e^{\epsilon N}$ for large $N$. Apply the same assertion starting from $B'$ and switching back. If $s_1(B_N)\le e^{-\epsilon N}$, either both minima are at most $N^{-K}$ or the reverse pair is bad. Both probabilities tend to zero.
\end{proof}

\section{The logarithm on the universal cover}\label{IV:sec:limits}

For fixed weights define $H_N=\left(\begin{smallmatrix}0&B_N\\ B_N^*&0\end{smallmatrix}\right)$ and $H$ similarly. Write $\nu_N,\nu$ for the normalized spectral laws. Choose $M>0$ larger than their common norm bound. We need an estimate on scales smaller than the reciprocal of the girth available from local exploration.

\begin{lemma}\label{IV:polys}
For every real polynomial $f$ of degree at most $l\ge1$,
\[
 \left|\E\int f\,d\nu_N-\int f\,d\nu\right|
 \le C l^4 N^{-1}\|f\|_{[-M,M]} .
\]
Also $\nu_N\to\nu$ weakly in probability.
\end{lemma}
\begin{proof}\proofmark{polys}
At fixed radius the lifted neighbourhood of a uniform vertex is a tree with probability $1-O(1/N)$, by exposing unused matches. Walks on that tree give the moments of $H$. Boundedness gives convergence in mean absolute deviation for each fixed polynomial, and then weak convergence.

For the rate use polynomial interpolation as in \cite[Lemma 7.1]{b43-hh}. Write the signed difference on the left as $E_N$. In a closed walk of length at most $l$, a pattern with $v_i$ distinct indices in each vertex fibre and $h_e$ distinct matches on each edge has factor
\[
 \frac{\prod_i (N)_{v_i}}{N\prod_e (N)_{h_e}}
\]
apart from constants, with falling factorials. Inconsistent prescriptions contribute zero. Connectedness gives $\sum v_i\le1+\sum h_e$. Hence for $N>l$,
\[
 Q(1/N) E_N=P(1/N),\qquad
 Q(x)=\prod_e\prod_{h=0}^{l-1}(1-hx),
\]
where $\deg P\le |E|l$ and $P(0)=0$. On $[0,1/n_0]$, $n_0=\lceil C_0 l^2\rceil$, $1/2\le Q\le1$ for large enough $C_0$. Every point is within $n_0^{-2}$ of $0$ or a sample $1/n$, $n\ge n_0$. Markov's inequality gives $\|P'\|\le2n_0(|E|l)^2\|P\|$, whence $\|P\|\le4\|f\|$ by absorption. Use $P(0)=0$ for $N\ge n_0$ and the trivial bound otherwise.
\end{proof}

\begin{lemma}\label{IV:tree}
If $\nu(\{0\})=0$, then $\nu([-t,t])\le C t^\gamma$ for some $\gamma>0$ and $0<t<1$.
\end{lemma}
\begin{proof}\proofmark{tree}
The function $F(t)=\int t^2/(t^2+x^2)\,d\nu(x)$ is algebraic. Indeed on the covering tree, for a vertex $v$ with the incoming edge $e$ deleted, the diagonal entry of $t(t^2+H^2)^{-1}$ on the resulting branch satisfies
\[
 h_{v,e}=\left(t+\sum_{f\sim v,\ f\ne e}|c_f|^2 h_{v(f),f}\right)^{-1},
\]
where $v(f)$ is the opposite end. This follows by Schur complementation at $it$, using bipartite symmetry. There are finitely many directed edge types. With $s=1/t$ and $h=s g$, the cleared equations have the form $g(1+s^2\sum |c_f|^2g')=1$, with identity Jacobian in the unknowns at $s=0$. The algebraic implicit function theorem gives algebraic germs. Including all edges gives the root entries, whose average after multiplication by $t$ is $F(t)$. Analytic continuation gives the polynomial relation on $t>0$.

Strip powers of $t$ from this relation so that its constant part in $t$ is a nonzero polynomial $P(F)$. Since $F(t)\to0$, zero has some finite multiplicity $k$ in $P$. Then $F(t)^k=O(t)$, proving the assertion by $\nu([-t,t])\le2F(t)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IV:bip}]\proofmark{bip}
By Lemma~\ref{IV:reduce} assume minimum degree three. On invertibility algebraicity gives $|\det B_N|\ge e^{-CN}$ by clearing denominators, taking the field norm and bounding the conjugate determinants by Hadamard's inequality. Proposition~\ref{IV:small} makes this event of probability tending to one. Truncating $\log|x|$ from below and using weak convergence gives $\int\log|x|\,d\nu\ge-C/b$, so Lemma~\ref{IV:tree} applies.

Majorize the indicator of $[-t,t]$ by a piecewise linear cutoff equal to zero outside $[-2t,2t]$ with Lipschitz constant $1/t$. Its Bernstein polynomial of degree $l$ on $[-M,M]$ is bounded by one and has uniform error $O(1/(t\sqrt l))$ by the binomial variance. By Lemma~\ref{IV:polys}, taking $l=\lfloor N^{1/8}\rfloor$,
\[
 \E\nu_N([-t,t])\le C(t^\gamma+N^{-1/32})\qquad (N^{-1/32}\le t\le1).
\]
Integrate against $dt/t$ up to a small fixed $\delta$. The result is $O(\delta^\gamma)+o(1)$. Below $N^{-1/32}$ the expected fraction at the endpoint times $K\log N$ tends to zero. This controls down to $N^{-K}$, increasing $K$ if needed. Below that, Proposition~\ref{IV:small} leaves at most one singular value with high probability and its negative logarithm divided by $N$ tends to zero in probability. Thus the truncation error tends to zero in probability as first $N\to\infty$ and then $\delta\downarrow0$. The integral of $\log|x|$ is the asserted normalized log determinant.
\end{proof}

\section{From algebraic shifts to the eigenvalue law}

In the bipartite model give an additional matching at each diagonal position weight $-z$. Multiplying on the left by the inverses of these matchings changes them to identities and leaves all the other permutations independent and uniform. In the free model the corresponding basis changes also preserve the joint law of the other generators. Thus the two singular laws are those of $A_N-zI$ and $A-zI$.

\begin{lemma}\label{IV:potential}
There is an open set $\mathcal O\subset\C$ of full planar measure on which $U_A$ is finite and continuous, and on whose algebraic points
\[
 U_N(z)=(bN)^{-1}\log|\det(A_N-zI)|\longrightarrow U_A(z)
 \quad\text{in probability}.
\]
\end{lemma}
\begin{proof}\proofmark{potential}
Discard zero edges. Order the strongly connected components so the matrices are block triangular. Their log determinants add with the corresponding dimension weights. For the free determinant this follows from the block triangular determinant formula \cite[Theorem 3.14]{b46-luck} at shifts where the diagonal blocks are injective of determinant class. We first treat one component.

For a strongly connected component, the diagonal matching makes the bipartite graph connected and each original edge belongs to a matching by extending a directed cycle with diagonal edges. Exclude zero and the eigenvalues of the base weighted adjacency matrix. A singleton with no arrows gives a single edge. In the cycle case the directed component is a directed cycle, say of length $k$ with weight product $a$. Off $|z|^k=|a|$, the normalized logarithm tends to $k^{-1}\log\max(|z|^k,|a|)$, by the determinant of $z^kI-aP$ for one uniform permutation and its limiting Haar law. The free model gives the same value by elimination. Otherwise Theorem~\ref{IV:bip} proves the claimed convergence and finiteness at all remaining algebraic points.

To extend continuity, perform the tree calculation of Lemma~\ref{IV:tree} with $z=x+iy$ as parameters. The same Jacobian gives a nonzero polynomial relation for $F(t,x,y)$, with coefficients polynomial in $t,x,y$ after clearing denominators. It holds for all $t>0$ by continuity and analytic continuation from large $t$. Remove common powers of $t$ and write the part at $t=0$ as $P(x,y,F)$. Since $F\to0$ at a dense set of shifts, $P(x,y,0)$ vanishes identically. Write $P=F^k R$ and remove the real algebraic set $R(x,y,0)=0$, where $k$ is maximal.

On a sufficiently small closed disk around any remaining point, $|R|$ is bounded below for $0\le F\le a$ for some $a>0$. For small $t$, $F$ cannot cross $a$ by the polynomial relation. At one algebraic point inside the disk $F\to0$, so continuity in $(x,y)$ forces $F<a$ throughout the disk for all sufficiently small $t$. Hence $F^k\le Ct$ uniformly there. This gives uniform logarithmic integrability at zero, and the truncated integrals are continuous by polynomial approximation. Intersect the resulting open sets for all components. All diagonal blocks there are injective of determinant class, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IV:lifts}]\proofmark{lifts}
From any subsequence pass to a further one with almost sure weak convergence of the singular laws on a countable dense set of shifts and almost sure convergence in Lemma~\ref{IV:potential} at a countable dense subset of $\mathcal O$. Lipschitz dependence of singular values on the shift extends weak convergence to every $z$. Work on this event. Let $\eta$ be any weak limit of eigenvalue laws along a further subsequence, all supported in a fixed disk. Then $U_N\to U_\eta$ in $L^1_{\rm loc}$ along that subsequence, by truncating the locally integrable translated logarithm. Extract once more for almost everywhere convergence. Truncation in the singular laws gives $U_\eta\le U_A$ almost everywhere.

At the chosen dense shifts truncating the eigenvalue logarithm instead gives $U_\eta\ge\limsup U_N=U_A$. Upper semicontinuity of $U_\eta$ and continuity of $U_A$ on $\mathcal O$ extend this inequality throughout $\mathcal O$. The potentials agree almost everywhere. Taking distributional Laplacians gives $\eta=\mu_A$, proving convergence in probability.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{IV:sumlaw}]\proofmark{sumlaw}
Use one vertex and the Brown measure of a sum of free Haar unitaries \cite{b43-hl,b43-hh}. For the product put the successive sums in cyclic block positions $(1,2),\ldots,(k,1)$. Taking the $k$th power gives all cyclic products on the diagonal. Their eigenvalue laws agree by the determinant identity for $XY$ and $YX$. For the free blocks the same identity for logarithmic determinants follows by eliminating either diagonal block of a two-by-two matrix with identity diagonal. Brown measure pushes forward by the power map by factoring $X^k-z$ and using multiplicativity. Apply Theorem~\ref{IV:lifts} and push forward.
\end{proof}

\section{Polynomials and rational functions from paths}\label{IV:sec:paths}

There is a way for the same permutation to occur in many terms without losing the count in Lemma~\ref{IV:pinned}. Assign it to one edge and sum over all visits to that edge. Divide the vertices into a nonempty set $V$ of visible vertices and a set $H$ of internal vertices. Use the block notation
\[
 A_N=\begin{pmatrix}D_N&C_N\\ B_N&T_N\end{pmatrix},
 \qquad X_N=D_N+C_N(I-T_N)^{-1}B_N .
\]
Here $B_N$ denotes the block from $V$ to $H$. Let $X$ be the corresponding expression in free Haar unitaries. Write $T_+$ for the scalar adjacency matrix on $H$ with each edge weight replaced by its modulus before summing.

\begin{maintheorem}\label{IV:feedback}
With algebraic weights and spectral radius $\rho(T_+)<1$, the eigenvalue law of $X_N$ converges weakly in probability to the Brown measure of $X$ with normalized trace on $V$. In particular this holds for every finite directed graph of paths through an acyclic internal subgraph, with any number of paths sharing the same edge.
\end{maintheorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, x=1cm,y=1cm,every node/.style={font=\small},
v/.style={circle,draw=MidnightBlue,fill=MidnightBlue!9,minimum size=7mm,inner sep=0pt},
h/.style={circle,draw,fill=white,minimum size=6mm,inner sep=0pt}]
\node[v] (a) at (0,0) {$v$};
\node[h] (b) at (3.18,0) {$h$};
\node[v] (c) at (6.36,0) {$v$};
\draw[->,thick] (a) to[bend left=26] node[above]{$P_1$}(b);
\draw[->,thick] (a) to[bend right=26] node[below]{$P_2$}(b);
\draw[->,thick] (b) to[bend left=26] node[above]{$P_3$}(c);
\draw[->,thick] (b) to[bend right=26] node[below]{$P_4$}(c);
\draw[->,BrickRed,thick] (b) to[out=65,in=115,looseness=6] node[above]{$aP_5$}(b);
\node[align=center] at (10.37,.08) {$\displaystyle (P_3+P_4)\sum_{k\ge0}(aP_5)^k(P_1+P_2)$\\[5pt] $|a|<1$};
\end{tikzpicture}
\caption{The two copies of $v$ denote one vertex. Each return from $v$ to $v$ through $h$ uses the same five matchings. With $a=0$ the two products ending in $P_1$ share that permutation. For $a\ne0$ arbitrarily high powers of $P_5$ occur.}
\label{IV:fig:feedback}
\end{figure}

\begin{proof}\proofmark{feedback}
For every $k$, block norms of $T_N^k$ are bounded entrywise by $T_+^k$, and the same holds in the free model. This proves uniform norm convergence of the inverse series. In particular all eigenvalue laws are supported in a common disk. Consider the pencil
\[
 K_N(z)=
 \begin{pmatrix}zI-D_N&-C_N\\-B_N&I-T_N\end{pmatrix}.
\]
Its log absolute determinant is the sum of those of $I-T_N$ and $zI-X_N$. The same formula holds for the logarithmic Fuglede--Kadison determinant with \emph{unnormalized} matrix trace, by triangular elimination. The log determinant of $I-T_N$ divided by $N$ converges to its free value by fixed-word convergence and the uniformly norm-convergent series for the logarithm. Equivalently, use polynomial approximation on the compact common singular interval bounded away from zero.

For the pencil the proof of Lemma~\ref{IV:potential} applies with diagonal matching weights $z$ on $V$ and $1$ on $H$, and with edge weights $-c_e$. Indeed the scalar base determinant is a polynomial with nonzero leading coefficient $\det(I-T_{\rm base})$ by the same spectral radius bound, where $T_{\rm base}$ retains the original scalar weights. A cycle meeting $V$ excludes only a circle, by comparing the product of the diagonal weights with the product along the cycle. An internal cycle component has absolute product below one. The tree equations are polynomial in the two real shift coordinates as before. Hence on the algebraic points of an open set of full measure we have convergence in probability of the normalized log determinant of $zI-X_N$ to the free potential, continuous on that set. Fixed-word convergence and uniform polynomial approximation of the inverse give weak convergence in probability of its singular laws at every shift. The two truncations in the proof of Theorem~\ref{IV:lifts} finish the argument.
\end{proof}

\Needspace{12\baselineskip}
\begin{corollary}\label{IV:formulas}
Take any expression formed from distinct independent uniform permutation matrices, each used once as a leaf, by addition, ordered multiplication and multiplication by algebraic scalars. Its unperturbed eigenvalue law converges weakly in probability to the Brown measure of the same expression in free Haar unitaries. Any of the input permutations may be inverted.
\end{corollary}
\begin{proof}\proofmark{formulas}
Represent a leaf by an edge from a source to a sink. Addition identifies sources and sinks of otherwise disjoint networks. Multiplication joins the sink of the right factor to the source of the left factor, since matrix products act from the rightmost factor first. A scalar multiplies every edge leaving the source. The resulting network is acyclic. Identify the final source and sink to form one visible vertex. The paths in Theorem~\ref{IV:feedback} give precisely the original expansion. Inversion preserves independence and the input laws.
\end{proof}

\section{Cofinal Schreier covers}\label{IV:sec:schreier}

A random lift can be inserted above any prescribed finite cover. This gives one deterministic nested sequence on which all the laws above hold together. Let $F_d$ be free of rank $d\ge2$. A subgroup $H$ of finite index gives the transitive right action on $H\backslash F_d$. Use the corresponding permutation matrices, writing $S_H$ for their sum.

\begin{corollary}\label{IV:chain}
There is a descending sequence of finite-index subgroups $H_n$ of $F_d$, cofinal among all finite-index subgroups, on which the conclusions of Theorems~\ref{IV:lifts} and \ref{IV:feedback} hold deterministically for all their algebraic data using distinct free basis elements on distinct edges. The same sequence works for every free basis. Moreover, for every such basis and every integer $m\ge2$,
\[
 \lim_n\frac{\log|\det(I-mS_{H_n})|}{[F_d:H_n]}
 =\tau\log|1-m(u_1+\cdots+u_d)|.
\]
The subgroups need not be normal. All rooted balls in the Schreier graphs agree with the corresponding free balls for each fixed radius and all sufficiently large $n$.
\end{corollary}

\begin{proof}\proofmark{chain}
Start with any transitive finite action. For each generator and each point of the action, give the arrow to its image an independent uniform matching on $N$ sheets. This defines a lifted action. For any other free basis these matchings are again independent uniform, conditional on the prescribed base. Indeed the change of basis bijects the sets of all lifts of the two base tuples, with inverse given by the inverse change of basis. The uniform measure on each set is product measure.

For a fixed test graph the lifted operator is therefore a random lift of the graph obtained by replacing its arrows first by the base permutations. The distinct labels on distinct edges ensure independence. The target trace is unchanged, since a word reducing to the identity closes over every starting point, and reduction of a backtrack commutes with lifting. For Theorem~\ref{IV:feedback}, the scalar matrix of absolute internal weights of the intermediate graph has powers with the same maximum row sums as the original one. Equivalently use the convergent series to compare all mixed moments, which determine the Brown law by shifted singular values.

For the determinant use the connected Schreier base with the extra diagonal matching of weight one and generator weights $-m$. It is matching covered of minimum degree $d+1$, since every colour is a perfect matching. The base determinant is one modulo $m$. Apply Theorem~\ref{IV:bip} and gauge the diagonal as in Lemma~\ref{IV:potential}.

The lift is transitive with probability tending to one. Relabel fibres along a spanning tree to make its matchings identities. At least two remaining matchings are independent uniform permutations. The probability that both preserve a common proper nonempty subset is at most $\sum_{s=1}^{N-1}\binom Ns^{-1}=o(1)$.

Enumerate all finite-index subgroups and all tests, including the bases. At stage $n$ intersect the preceding stabilizer with the next listed subgroup. Lift the coset action of the intersection, choosing a transitive lift satisfying the first $n$ tests within $1/n$ in any metric for weak convergence or in absolute value for determinants. Take a stabilizer above the distinguished coset. This gives the prescribed inclusions. For fixed radius, residual finiteness gives a finite-index normal subgroup excluding all nonidentity words up to twice the radius plus one. Eventually every stabilizer is contained in it.
\end{proof}

\begin{research}\label{question-4}
Does the fixed-parameter logarithmic determinant theorem for matching-covered bases hold with arbitrary complex weights satisfying the same invertibility condition? The finite-field step uses a common number field. A positive answer would remove that hypothesis even at a prescribed shift.
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}

\end{document}